\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Zero-cycles over totally real fields and triple products over the algebraic numbers},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2.1em,nosep,label=\textup{(\roman*)}}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbf P}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\cor}{\operatorname{cor}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\Ab}{\mathrm{ab}}
\newcommand{\mK}{\mathcal K}
\newcommand{\mB}{\mathcal B}
\newcommand{\mA}{\mathcal A}
\newcommand{\mC}{\mathcal C}
\newcommand{\mM}{\mathcal M}
\newcommand{\mL}{\mathcal L}

\newcommand{\ov}{\overline}
\newcommand{\mycite}[1]{\cite[#1]{ATC}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Zero-cycles over totally real fields\\and triple products over the algebraic numbers\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
Conditional on the cited arithmetic tensor curve results, we prove integral vanishing over $\ov{\Q}$ of the exterior product of degree-zero divisors on two elliptic curves with any degree-zero zero-cycle on a smooth projective connected variety. The curves must admit models over a common totally real field $L$ of odd degree and may coincide. In every dimension, incidence identifies the degree-zero Chow group of a generalized Kummer variety of the pair with the Albanese kernel of the product. We first extend OpenAI's zero-cycle theorem over $\Q$ to $L$. For curves nonisogenous over $L$, or for two CM curves, degree and addition determine the rational Chow group. In the nonisogenous case we prescribe all finite boundaries simultaneously with the doubly odd horizontal boundary. The descent uses a sum of local indices and a specialization detecting failure to lift on local points. It gives simultaneous twists of rank one and a regulator cokernel bound. To pass to $\ov{\Q}$ we move to odd totally real points, twist two of three factors and separate conjugates by Weil restriction.

\section{The zero-cycle theorem}

Let $L$ be totally real of odd degree $d$ over $\Q$. For an abelian group $M$ put $M_{\Q}=M\otimes_{\Z}\Q$. On a product of elliptic curves, addition sends a closed point to the sums of its conjugates on the two axes. We use all closed points, with arbitrary residue fields.

\begin{theorem}\label{th:main}
Let $E_1,E_2$ be elliptic curves over $L$. Suppose they are nonisogenous over $L$ or both have geometric complex multiplication. Then degree and addition give an isomorphism
\[
 \CH_0(E_1\times E_2)_{\Q}
 \ \xrightarrow{\ \sim\ }\ \Q\oplus E_1(L)_{\Q}\oplus E_2(L)_{\Q} .
\]
\end{theorem}

This is the torsion assertion for the Albanese kernel in the Bloch--Beilinson problem, in the formulation of Gazaki and Love \cite[Conjecture~1.2]{GL}. The residue fields matter. Even if every product of degree-zero divisors on the two curves defined over $L$ were known to vanish rationally, one would still have to control traces of products taken over a common extension. For results on subgroups generated by special points see \cite[Section~4]{GL} and \cite[Theorem~1.2]{GL2}.

OpenAI \mycite{Theorem~1.3} gives the assertion over $\Q$ and \mycite{Proposition~3.2} prescribes the two boundaries in the nonisogenous case. We extend the latter result in Theorem~\ref{th:joint}. In particular the curves here can be defined initially over $L$. They may become isogenous over an extension. Corollaries~\ref{cor:multi} and \ref{cor:curves} give consequences for multiquadratic extensions, products of curves with split Jacobians and Kummer surfaces. The non-CM square remains outside Theorem~\ref{th:main}.

The extension in the ground field also has a geometric consequence. Two of the three factors in the next theorem carry an arithmetic condition. The points and the last factor do not.

\begin{theorem}\label{th:exterior}
Let $\Omega=\ov{\Q}$ and let $E_1,E_2/L$ be any two elliptic curves. For every smooth projective connected $Y/\Omega$, all $P\in E_1(\Omega)$, $Q\in E_2(\Omega)$ and every degree-zero zero-cycle $z$ with integer coefficients on $Y$,
\[
 ([P]-[0])\boxtimes([Q]-[0])\boxtimes z=0
 \quad\text{in }\CH_0(E_{1,\Omega}\times E_{2,\Omega}\times Y).
\]
The assertion persists on replacing either elliptic curve by any curve isogenous to it over $\Omega$.
\end{theorem}

For example, the Pontryagin cube of the ideal of degree-zero classes vanishes integrally on \emph{all} powers of a single $E/\Q$ over $\Omega$. On the Kummer surface of $E^2$ every pair of degree-zero zero-cycles has zero exterior product. Theorem~\ref{th:incidence} identifies the degree-zero group of every generalized Kummer variety of $E^2$ with the same Albanese kernel of $E^2$ over $\Omega$, integrally in every dimension. Corollaries~\ref{cor:nil}--\ref{cor:structure} give consequences for correspondences, Somekawa groups and number fields. The proof uses a simultaneous quadratic twist on two of three factors. That twist removes the isogeny obstruction on the first pair while preserving the full odd component. Even then, a relation on the sum of conjugates of a point gives no immediate relation on its individual terms. We use the different coordinates of a Weil restriction to recover one term at a time.

\paragraph{Arithmetic inputs.}
All results using the arithmetic tensor curve series are conditional on the cited results of its December 30, 2026 preprints. We use the fixed versions in the references. In particular we take the successive prime prescription theorem \mycite{Theorem~16.1} as an input, including its analytic and uniformity assertions. This is the arithmetic input for the twist construction. For the Albanese kernel we also use cuspidal reciprocity \cite[Theorem~18.1]{Rec}, the central order formula \cite[Corollary~1.3]{Orders}, and the geometric, automorphic and CM results of \mycite{Sections~9 and 29--37}. The regulator comparison uses in addition \cite{Density,Mixed} and the local calculations in \mycite{Sections~2--4}. We do not give independent proofs of these inputs.

\paragraph{The local obstruction.}
Consider a full rational two-torsion plane. Over $\Q_2$ one can distinguish two of the three roots of the cubic by their smaller distance. For a concrete failure, let $r$ be a root of $x^3+x^2-2x-1$. Its discriminant is $49$ and it is irreducible modulo two, so $\Q(r)$ is totally real cubic with residue field $\F_8$ at two. On $y^2=x(x-1)(x-r)$ all three pairwise distances are one. Even when each completion makes a distinction, the preferred lines can vary. The obstruction is global. A map of rank one between binary planes may preserve the local conditions on the two sides of the descent. To exclude all such maps one needs a strict inequality for \emph{every} stable line with a single choice of representatives.

The sum in \eqref{eq:half} is always a half-integer. Applied on a finite isogeny tree it gives strict inequalities in all the needed directions at once. A second problem then arises. An equivariant lift to torsion of high order can stop preserving local points before it stops being equivariant. A test using Frobenius alone misses this change. Proposition~\ref{prop:axis} allows a freely chosen dyadic point on one sheet with all other coordinates arbitrarily divisible. In \eqref{eq:change} the new local error changes by exactly the map already used to test the binary condition. This identifies the precise lifting level which controls the group at two.

\begin{theorem}\label{th:rank}
For any two elliptic curves over $L$ there exists a totally real odd-degree extension $k/L$, which may be taken linearly disjoint from any one prescribed finite extension, with the following property. For each $m\ge1$ there are infinitely many totally real cubic fields $F/k$ up to $k$-isomorphism, each with $m$ jointly linearly disjoint dihedral extensions of order eight. In each there are a CM quadratic field $K/F$ and a totally real quadratic field $K^+/F$ with common quadratic twists of the two curves over each field having rank one. Both twisting extensions have the given dihedral normal closure over $F$.

For nonisogenous curves, choose the representatives of Section~\ref{s:lifts}. For each representative the Tate--Shafarevich groups on the two twists are abstractly isomorphic and
\[
 \Sha(A_i/K)[2^\infty]\simeq\Sha(A_i^+/K^+)[2^\infty]
       \simeq (\Z/2^{n-1}\Z)^{2h},
\]
where $h=0$ or $1$ records a compatible binary identification and $n$ is specified by \eqref{eq:height} when $h=1$.
\end{theorem}

The theorem follows from Proposition~\ref{prop:setup} and Corollary~\ref{cor:twist}. It extends the rank and $2$-primary assertions of \mycite{Theorem~15.1}. Theorem~\ref{th:reg} bounds the higher regulator cokernel, for a nonisogenous pair, by the number of real embeddings at which there is no real isogeny. The full higher regulator assertion over $\Q$ in \mycite{Theorem~1.2} also uses a modular unit. Our general ground field argument for the finite boundaries does not require a modular parametrization over $\Q$.

\section{The last lift that preserves local points}\label{s:lifts}

Throughout, $L$ is totally real of odd degree $d$. Write $G_H$ for the absolute Galois group of any field $H$ in use. We start with two elliptic curves nonisogenous over $L$. We are free to pass to $L$-isogenous curves for now. Write
\[
 T_i=T_2 E_i,\quad V_i=T_i/2T_i=E_i[2],\quad S_i=V_i-\{0\},
 \quad d_i=\dim_{\F_2}V_i^{G_L}.
\]
Let $\rho_i$ denote the action on $T_i$ and $G$ the joint image on the two $V_i$. We use the alternating Weil pairing on $V_i$ with values written in $\F_2$. The local image of $E_i(M)/2^r$ in $H^1(M,E_i[2^r])$ is denoted by $\mK_{i,r}(M)$, with boundary map $\kappa_{i,r}$. At level one we sometimes suppress $r$. We use a superscript for a quadratic twist.

\subsection{A choice of representatives using all places at two}

For a local condition on a finite binary module $V$ over a completion $M$, and a submodule $W$, set
\begin{align*}
 \mL_M(W)&=\big(H^1(M,W)\to H^1(M,V)\big)^{-1}\mL_M(V),\\
 e_M(W)&=\dim\mL_M(W)-\dim H^0(M,W).
\end{align*}
For a stable line $l$ in a plane put $\beta_M(l)=e_M(l)-e_M(V)/2$.
This expression uses the full inverse image. In particular
$e_M(W)=\dim Z^1_{\mL}(M,W)-\dim W$ for the space of allowed cocycles.
For a local Kummer condition at a finite place, including a common twist on both ends of an isogeny, let $\phi$ be the quotient by $l$. Then
\begin{equation}\label{eq:index}
 e_M(V)=\begin{cases}
 [M:\Q_2]&\text{at two},\\
 0&\text{elsewhere},
 \end{cases}
 \qquad e_M(l)=\log_2\frac{\#\coker\phi(M)}{\#\ker\phi(M)}.
\end{equation}
Indeed the inverse image is the connecting image for $\phi$, by mapping to the cohomology of the curve. For doubling, compute the index on a deep formal subgroup using the logarithm. Passing to the full group leaves the ratio unchanged by finiteness of the quotient. The ratios multiply under composition. In particular the reverse isogeny has opposite $\beta_M$.

Consider the fixed subtree for $G_L$ in the lattice tree of the rational Tate module. Each vertex is realized by an $L$-isogenous curve. Scale its lattice to contain the original lattice and divide the curve by the resulting finite subgroup. The tree is finite. Indeed an infinite ray would give a stable line on the rational Tate module by taking the inverse limit of the primitive cyclic directions along the ray. Faltings's theorem \cite{Fal} gives semisimplicity and scalar commutant, since endomorphisms over a real field act by real scalars in the complex uniformization and the geometric algebra is $\Q$ or imaginary quadratic. This excludes the line. The possible valencies are $0,1,3$, from the fixed nonzero points of $V$. Call a vertex of valency three full. Full vertices, if present, form a connected subtree. These are the tree facts of \mycite{Lemma~10.1}.

Here is the change in the choice of vertex. For each oriented edge define
\begin{equation}\label{eq:half}
 B_2(l)=\sum_{v\mid 2}\beta_{L_v}(l)
       =\sum_{v\mid 2} e_{L_v}(l)-d/2 \ \in\ \Z+\tfrac12
\end{equation}
using the untwisted curves. Every edge has a direction of strictly negative sum, even if the two ends are indistinguishable at all odd tests. We use the following choices.
\begin{enumerate}
 \item For a single vertex keep it. Its plane is simple.
 \item If there are two vertices and neither is full, the actions on the two planes are nontrivial quadratic characters acting by transpositions. Fix one total order on all such characters for both trees. Choose the earlier character. In a tie choose the end with $B_2(l)<0$ towards its neighbor.
 \item In the full subtree direct each edge towards the end at which the sum for the reverse trip is negative. Take a sink. Every edge from it to a full neighbor then has $B_2(l)<0$ in the outgoing direction.
\end{enumerate}
These cases exhaust the trees. In a tie in (ii), both planes split at every real place. In the equation $y^2=x(x^2+ax+b)$ exhibiting the isogeny, the two squareclasses are $a^2-4b$ and $b$. At each embedding at least one is positive. If they agree both are positive.

\begin{lemma}\label{lem:weights}
Fix any common finite Galois quotient $G^+$ recording the actions at least modulo four on the chosen representatives. For each element $g$ of $2$-power order and each choice of $b_i\in S_i^g$, use a test of type $\theta=(g,b_1,b_2)$ at a good odd place with this Frobenius, with a common ramified quadratic twist. There are strictly positive rational weights $\nu_\theta$ such that on every stable line of either plane
\[
 B_2(l)+\sum_\theta\nu_\theta\beta_\theta(l)<0.
\]
In case \textup{(ii)} with distinct characters the sum can be made less than $-10d$.
\end{lemma}

\begin{proof}
The neighbor plane $V'$ across $l$ is recorded since one changes the lattice by index two. The odd test gives
$\beta_\theta(l)=\dim(V')^g-\dim V^g$.
Inertia acts by a sign on the twisted Tate module, so the local $2$-primary torsion consists of the Frobenius-fixed points killed by two. Modulo this torsion the point groups are uniquely $2$-divisible. Apply \eqref{eq:index}.

Use mass proportional to $1+\sum_\chi a_\chi\chi(g)$ on $G^+$ with strictly decreasing positive rational coefficients in the chosen order and sum less than one. As in \mycite{Proposition~10.3}, raise elements to the odd part of $|G^+|$ and distribute each resulting mass equally over the label choices. The power map preserves the signs and hits every $2$-element. On a quadratic plane the expected fixed dimension is $1+(1+a_\chi)/2$. A full plane has fixed dimension two. Thus the average difference is strictly negative for unequal ends and for edges from full to nonfull, and zero in all other cases under consideration. Scaling all masses by the same large rational number proves the claim by \eqref{eq:half}.
\end{proof}

\subsection{Two obstructions at consecutive levels}

Call a $G$-map $f:V_j\to V_i$ weak if it admits an equivariant lift modulo four. Call it compatible if it is weak and preserves the Kummer images at level one at every $L_v$, $v\mid2$. These are conditions over the given completions. We do not require preservation over their extensions.

On the subgroup acting trivially on $V_i$ put $t_i(g)=(\rho_i(g)-1)/2\bmod 2$. On the common kernel for $i,j$ the first obstruction is
\begin{equation}\label{eq:comm}
 T_f(g)=t_i(g)f-f t_j(g).
\end{equation}
For $i=j$ use just the kernel on $V_i$. A $G$-map is weak exactly when $T_f=0$. More generally let $A:T_j\to T_i$ be integral and equivariant modulo $2^r$. To lift it one level the only test is vanishing on that kernel of
\[
 \Delta_A(g)=2^{-r}(\rho_i(g)A-A\rho_j(g))\bmod 2.
\]
Indeed on multiplying the expression by $\rho_j(g)^{-1}$ we get a cocycle. If it descends to the joint binary image $G_{ij}$, it is a coboundary. To see this, restrict to a Sylow two-subgroup, which acts on suitable bases of the two planes by permutations. Stabilizing a matrix unit forces trivial action on both planes. The matrix module is thus free on restriction and restriction on $H^1$ is injective. Adding $2^r$ times a lift of a cobounding matrix gives the assertion. This is the lifting calculation in \mycite{Lemma~10.2}. Each restricted test is additive, so it suffices to test elements of $2$-power order in a quotient recording the matrices to the required precision.

\begin{proposition}\label{prop:compat}
Every nonzero compatible map is an isomorphism with compatible inverse. The compatible endomorphisms of either plane are the scalars. The dimension $h$ of compatible maps between the two planes is zero or one, in either direction.
\end{proposition}

\begin{proof}
A weak map preserves the odd test spaces. On a ramified twist every point agrees, up to a uniquely $2$-divisible formal point after untwisting, with its two-torsion reduction label. Halving that label computes its binary boundary, which an equivariant lift modulo four transports to the boundary of its image. Equivariance survives the common twist.

If $f$ has rank one, take the kernel $l$ and image $l'$. On allowed cocycles the kernel is the allowed space for $l$ and the image lies in that for $l'$. Subtract coefficient dimensions to obtain $e_M(V_j)\le e_M(l)+e_M(l')$. The two planes have the same $e_M$, so $\beta_M(l)+\beta_M(l')\ge0$. Summing over the dyadic places and the weighted odd tests contradicts Lemma~\ref{lem:weights}. An isomorphism induces equality of the two Kummer images since their dimensions agree by \eqref{eq:index}. Its lift has an inverse.

A nonscalar invertible endomorphism of order two would give a nonzero compatible map of rank one on subtracting the identity. For one of order three, the binary Galois image lies in its cyclic centralizer. A real conjugation $c$ therefore fixes the plane pointwise. Writing $\rho_i(c)=1+2A$ gives $A^2=-A$ and $\operatorname{tr} A=-1$, since conjugation has eigenvalues $1,-1$. Hence $t_i(c)$ is a rank-one idempotent. An element of order three cannot commute with it, contradicting \eqref{eq:comm}. Composition with any compatible isomorphism now proves uniqueness.
\end{proof}

\subsection{The local error on the top layer}\label{s:top}

When $h=1$ call the planes linked and write $f_{ij}$ for the compatible identification. Let $n$ be the largest integer $r\ge2$ for which $f_{ij}$ lifts to an isomorphism
\begin{equation}\label{eq:height}
 A:E_j[2^r]\longrightarrow E_i[2^r]\quad\text{over }L,\qquad
 A_*\mK_{j,r-1}(L_v)=\mK_{i,r-1}(L_v)\quad(v\mid2).
\end{equation}
In the second condition use the reduction of $A$. Inclusion suffices. The cardinality of a local quotient by $2^a$ is $2^{a[L_v:\Q_2]}$ times the number of rational $2^a$-torsion points, by the same index calculation. The two cardinalities coincide. Thus the maximum is independent of direction. It exists since $r=2$ works, and unbounded lifts would give an intertwiner of the full Tate modules by compactness, contrary to \cite{Fal}. Choose integral lifts $A_{ij}$ inverse to each other, equivariant modulo $2^n$. If $h=0$ set $n=2$ by convention and omit all top-layer tests. Fix $G^+$ from now on to record both actions modulo $2^{n+1}$ and the action on the geometric homomorphisms between the curves. Use Lemma~\ref{lem:weights} for this quotient. This involves no circular choice. The representatives use only the fixed order of the quadratic characters and the dyadic indices. Compatibility is then a property over $L$, independent of the weights.

For $M=L_v$ at two, the map $A=A_{ij}$ gives a homomorphism
\begin{equation}\label{eq:xi}
 \eta_{A,M}:E_j(M)/2\longrightarrow H^1(M,V_i)/\mK_i(M).
\end{equation}
Indeed subtract from $A_*\kappa_{j,n}(P)$ any Kummer class agreeing one level below. Such a class exists by \eqref{eq:height} and surjectivity of reduction on point quotients. Lift the difference back under the coefficient inclusion $V_i\hookrightarrow E_i[2^n]$. The inverse image of the Kummer space under this inclusion is precisely $\mK_i(M)$, by the maps to $H^1(M,E_i)$. Thus the resulting coset is unique and additive, so factors through points modulo two. It vanishes identically exactly when the Kummer condition is preserved at level $n$.

For any $G$-map $u:V_j\to V_i$ let $\widehat u$ be an integral lift. Replacing $A$ by $A'=A+2^{n-1}\widehat u$ preserves \eqref{eq:height} at $r=n$ and gives
\begin{equation}\label{eq:change}
 \Delta_{A'}=\Delta_A+T_u,\qquad
 \eta_{A',M}(P)=\eta_{A,M}(P)+u_*\kappa_j(P)\pmod{\mK_i(M)}.
\end{equation}
The first identity is on the common splitting subgroup. The second follows by factoring the change in the coefficient map through $V_j$.

\begin{lemma}\label{lem:test}
For a variable $u\in\Hom_G(V_j,V_i)$ consider the following binary linear functionals.
\begin{enumerate}
 \item For $g$ of $2$-power order in $G^+$ acting trivially on $V_i,V_j$, use
 $\langle z,T_u(g)e\rangle$ with $e\in V_j$, $z\in V_i$.
 \item For $M=L_v$ at two use $(x,u_*\kappa_j(P))_M$ with $x\in\mK_i(M)$ and $P\in E_j(M)/2$. Here $(\, ,\,)_M$ is the local Tate pairing.
\end{enumerate}
Their common kernel is the compatible space. For linked planes and $i\ne j$, append to each functional the coordinate
\[
 \langle z,\Delta_{A_{ij}}(g)e\rangle
 \quad\text{or}\quad (x,\eta_{A_{ij},M}(P))_M,
\]
respectively. The extended vectors span the full dual of the quotient by the compatible space together with one additional dimension.
\end{lemma}

\begin{proof}
The first family tests weakness. The Kummer image is its own annihilator by local duality \cite{Milne}, so the second family tests precisely preservation at two. If the last coordinate were dependent there would be a single $u$ giving all its values. After \eqref{eq:change} the restricted obstruction would vanish and all $\eta_{A',M}$ would be zero. The cocycle argument would lift $A'$ modulo $2^{n+1}$ by a correction divisible by $2^n$. This keeps the level-$n$ local property, contradicting maximality in \eqref{eq:height}.
\end{proof}

The distinction between the two levels in \eqref{eq:height} is essential to the argument. The lower level produces a Selmer class. The failure one step later may be visible solely on local points. We next construct the specializations that read precisely this error.

\section{A specialization with prescribed dyadic point classes}\label{s:pencil}

We use the family in \mycite{Sections~9 and 11}. We recall precisely which parts of its geometry enter. For the representatives above it gives a smooth geometrically integral parameter surface and a tower
\[
 C\longrightarrow D\longrightarrow\PP^1_t
\]
of two double covers, with maps $u_i:C\to E_i$ of degree three. The top involution acts by simultaneous negation. The six branch values of the lower cover will be called A marks. The upper cover ramifies on one sheet over each of six further values, the B marks. These are labeled by the two triples $S_i$, with image at a ramified point equal to its label on axis $i$ and zero on the other axis. The surface $P^{\triangle}$ choosing a triple of A marks has geometrically connected ordering cover with group $\mathfrak S_3^2$ for the two triples. Evaluation above a variable A mark dominates $(E_1\times E_2)/\{\pm 1\}$. These assertions use the geometric calculation of \mycite{Lemma~9.1 and Sections~9.2--9.3}. Its equations are defined over the coefficient field of the two short Weierstrass equations. The separation, dominance and geometric monodromy calculations take place over $\C$, so they apply after embedding $L$ in $\C$.

Over an unmarked value write $K$ for the quadratic algebra on the lower cover and $s$ for the squareclass on it defining the upper cover. The two maps give points on the common twists over $K$. At a split lower fiber we speak of the two sheets. At an odd test we require a product of opens in $P^{\triangle}$ and on the line on which $K$ splits, both classes are the same ramified class, and the two reductions after untwisting are $(b_1,0),(0,b_2)$. This is precisely \mycite{Lemma~9.4}. Its statement allows any local field of characteristic zero and any rational labels.

\begin{proposition}\label{prop:axis}
Let $M$ be a finite extension of $\Q_2$. Fix $a\ge1$. One can prescribe on one sheet any class of $E_1(M)/2^a$ up to sign, with all other coordinates on both sheets zero modulo $2^a$. The lower and both upper fibers split. The same holds on interchanging the axes. These are nonempty open conditions on the parameter and a regular value. One can use three distinct rational values with the same prescription.
\end{proposition}

\begin{proof}
Write $y_i^2=f_i(x_i)$ with $f_i$ monic depressed cubics. We give the calculation because varying a two-torsion label alone need not detect the map \eqref{eq:xi}. Put both cubics in the affine frames
\[
 X=\lambda x_1-1-\zeta,\qquad U=\mu x_2+1-\zeta
\]
where the translation removes the linear term of their difference. Thus $f(X)=\lambda^3 f_1(x_1)$ and $g(U)=\mu^3 f_2(x_2)$ have the form
\[
 f(X)=X^3+a_0X^2+bX+c+d_0e,\quad
 g(U)=U^3+d_0U^2+bU+c+a_0e.
\]
The orientation parameter is a choice of square root of $e(\lambda\mu)^3$. Write $h_0=c/e$ and $m=t^2-h_0t+e$. The residual quadratic of \mycite{Section~9.1} reads
\begin{align*}
 e g(t)Y^2+\ell(t)Y+e\,m(t)f(t)&=0,\qquad
 X=t+Y,\qquad U=t+m(t)/Y,\\
 \ell(t)&=e\big((a_0-t+2h_0)g(t)+m(t)g'(t)\big)\\
 &\hspace{9mm}-\tfrac14\big((b-3e)t+3c+2a_0e\big)^2.
\end{align*}
Its discriminant is $\Phi=\ell^2-4e^2mfg$. The two original radicands have square product on either sheet by the defining equation of the oriented pencil.

Choose a representative $P$ of the desired class away from the origin and two-torsion, possible since the multiple subgroup is open and infinite. Let $\lambda,\mu$ approach zero in the squareclasses of $3/8,-2$, respectively, and set
\[
 t=-1-\zeta+\lambda x_1(P).
\]
Then $\zeta\to0$, $e\to-1/3$, $h_0\to0$, and $e\lambda\mu$ is a square for sufficiently small parameters. The limiting discriminant polynomial $(4t^2-1)^3/27$ has two coprime cubic factors. Hensel factorization gives a rational triple, so the parameters lift to $P^{\triangle}(M)$. Work off the exceptional algebraic loci, possible in every sufficiently small open by density of the smooth family. At our value,
\[
 f(t)=\lambda^3 f_1(x_1(P)),\quad
 g(t)\to-8,\quad m(t)\to2/3,\quad \ell(t)\to-1.
\]
The residual roots tend to $0$ and $3/8$, so are rational and simple. On the first sheet $Y=O(\lambda^3)$, whence $x_1\to x_1(P)$ and $U$ tends to infinity. The first radicand is a nonzero square near this limit. On the other sheet
\[
 X\to-5/8,\qquad U\to-1+(2/3)/(3/8)=7/9.
\]
There $x_1\sim(3/8)/\lambda$ and $x_2\sim(-2/9)/\mu$. Both tend to infinity in the squareclass of one, so both monic cubic values are squares. It follows that both upper fibers split and the only nonzero limiting elliptic coordinate is $\pm P$. Changing $t$ slightly preserves the congruences and permits three distinct unmarked values. Interchanging the input curves and negating the common frame interchanges the axes.
\end{proof}

\subsection{A reference divisor at the boundary}\label{s:arc}

Include a free effective cubic $\gamma$ on the line among the parameters. The open variety $T\subset P^{\triangle}\times\operatorname{Sym}^3\PP^1$ where $\gamma$ is reduced and avoids all marks has a degree-twelve étale cover $\mathcal D$ obtained by pulling $\gamma$ back to $C$. The ordering cover of the A triples stays geometrically connected. We need a rational point on a compactification at which all exceptional local prescriptions can be approximated. The free cubic lets us use Proposition~\ref{prop:axis} even at places at which the final divisor must stay arbitrarily close to a reference divisor.

\begin{lemma}\label{lem:arc}
There is a rational boundary point $y$ in a smooth projective compactification of $T$, with a finite smooth curve jet there, with the following property. On any smooth curve with this jet, near $y$ over any fixed finite extension of a nonarchimedean completion of $L$, all three roots of $\gamma$ have split lower and upper fibers over their respective root fields. On both sheets the point pairs tend to the same pair $(0,b_2)$ indexed by the corresponding $b_2\in S_2$.
\end{lemma}

\begin{proof}
Use the compactification of \mycite{Lemma~9.3} times $\operatorname{Sym}^3\PP^1$. In the étale chart with coordinates $\lambda,v=\mu/\lambda+3$ take the arc $\lambda=v^2$. The normalized orientation tends to $3$, and the chosen A triple specializes to $(t+1/2)^3$. Over a splitting field of $S_2$, the three branches $a_b(v)$ are algebraic power series, permuted as their labels, by the simple implicit equations in that lemma. Their pairwise differences have finite orders. At the branch itself $v^2 x_1\to4/9$ and $x_2\to x_2(b)$.

Instead of the branch take
\[
 a'_b=a_b+v^{2N}\Phi'(a_b),\qquad
 \gamma=\prod_{b\in S_2}(t-a'_b).
\]
The product is defined over $L[[v]]$. Taylor expansion in the integral series ring gives
\[
 \Phi(a'_b)=v^{2N}\Phi'(a_b)^2\bigl(1+O(v^{2N})\bigr).
\]
For $N$ sufficiently large the three roots retain their stabilizers, avoid all marks, and the two square roots at each are defined over the field of its label. The formulas for $X,U$ involve only rational operations in the parameters, $t$ and $\sqrt{\Phi}$. At $t=a_b$ their denominators are nonzero as Laurent series. Taking $N$ larger than the finitely many orders needed in these operations preserves both displayed coordinate limits on both sheets. In particular $v^6 f_1(x_1)$ has nonzero square limit $(4/9)^3$. This gives splitting of the upper cover and the asserted point limits.

Only finitely many initial terms are needed. Indeed root separation and nonvanishing of the derivatives have finite orders. Hensel lifting beyond twice these orders gives labeled roots with arbitrarily many of the same initial terms from a sufficiently long coefficient jet. Apply this first to the cubics and then to the two square roots after extracting the leading powers. The resulting algebraic series on a smooth curve converge locally over every fixed completion by the implicit function theorem after the same rescaling. The coordinate $v$ has order one, so truncation gives a smooth curve jet over $L$. Finitely many extensions of a fixed local field of bounded degree suffice, up to isomorphism, if uniform proximity in bounded degree is required.
\end{proof}

\section{Moving the pencil and the cubic together}\label{s:move}

For this section let $b(P,Q)$ be any $G_L$-invariant biadditive function on the two groups of geometric points, with values in $\C$, satisfying the following property. Sum it on a divisor over $H/L$ by summing over all geometric points with multiplicities for one embedding of $H$ over $L$. This gives the same result for every such embedding. We use the term trace for this sum. In particular extending the divisor's base field keeps this convention, and tracing it back multiplies the value by the relative degree.

\medskip
\noindent\textit{Movement property.}
For every bound $c$ there is a finite set $\Sigma(c)$ of places of $L$, all finite, with the following property over every number field $H\supset L$. Let $Y\to B$ be a finite cover of smooth projective curves over $H$, with $B$ geometrically integral. Let $Y\to E_i$ have degree $\le c$ on each geometric component. For an effective divisor on $B$, its pullback trace is unchanged under sufficiently close approximation in its complete linear system at the places over $\Sigma(c)$.

\medskip
We prove this property for the symbols required here in Section~\ref{s:cycles}. Only the exceptional set needs to be uniform. Precision is allowed to depend on the divisor and the cover.

\begin{proposition}\label{prop:setup}
There exist totally real extensions $k/L$ of arbitrarily large odd degree $D_0$, pencils over $k$ and local opens of separable cubic divisors as follows. The joint image over $k$ on the orderings of the A triples and on the fixed quotient is $\mathfrak S_3^2\times G^+$. One may impose disjointness from a fixed finite extension of $L$. All marks are finite, and the lower fiber is complex near infinity at every real embedding.

There is a finite set $S_0$ containing the archimedean, bad and dyadic places and all places of residue cardinality $\le100$. Off $S_0$ the maps, covers and distinct integral marks have good reduction with their branching and labels. At every finite place of $S_0$ the open requires at each root a split lower cover and the same squareclass on both sheets. At bad and dyadic places this class is trivial. In addition the following hold along the family as $D_0\to\infty$.
\begin{enumerate}
 \item There are $(\nu_\theta+o(1))D_0$ places of each odd test type in Lemma~\ref{lem:weights}, with a split cubic and the prescription of Section~\ref{s:pencil} at all three roots. The remaining odd finite places of $S_0$ number $o(D_0)$.
 \item For each $v\mid2$ there are $D_0-o(D_0)$ designated places with completion $L_v$ and split cubic. For each axis, every local point class modulo $2^{n+1}$ up to sign, including zero, occurs as in Proposition~\ref{prop:axis} on a positive proportion of these places. Use the same prescription on all three roots. At the other dyadic places and all odd bad places the two points on each curve agree modulo $2^{n+1}$ with one common two-torsion label on the two sheets at each root.
 \item If $b\ne0$, every global separable cubic divisor satisfying the finite prescriptions and avoiding the marks and infinity has nonzero trace on pullback to $C$.
\end{enumerate}
\end{proposition}

\begin{proof}
We give the details of both movements. In the first, the reference cubic is part of the parameter. This separates the choice of local point classes from the precision required in the second.

\paragraph{A point with nonzero trace.}
Take $\Sigma_C=\Sigma(3)$, enlarged by the bad and dyadic places. Suppose $b\ne0$. Some geometric pencil has nonzero trace over a triple of A marks. In fact if all triples in any pencil gave zero, the six values at the marks would coincide by comparing triples with two common entries, and then be zero. The two lifts have equal value by simultaneous negation and the lower ramification contributes the same multiplicity at each mark. Vanishing for every pencil now gives vanishing on a nonempty open of the product by dominance. Translating an arbitrary geometric pair into this open by torsion points preserves its value, a contradiction. Over a field of definition of the chosen pencil and triple, move that triple to a regular $\gamma$ in its linear system, approximating at all places over $\Sigma_C$. The trace stays nonzero. Thus some closed point $x$ of $T$ has nonzero trace on $\mathcal D_x$, also after summing over its conjugates over $L$. When $b=0$ use any closed point.

\paragraph{A curve of bounded complexity.}
Cut out a curve $B$ in the smooth compactification by four sufficiently ample hypersurfaces through $x$ and the jet at $y$ of Lemma~\ref{lem:arc}. Choose the degrees once, large enough also for independently prescribed first jets at a bounded number of extra points. Here the number at a single completion is bounded by the finite list of dyadic prescriptions, or one at an odd test place. In a projective embedding any length-$m$ scheme over the algebraic closure is separated by degree $m-1$, as follows by growing the span of affine monomials in its algebra until stable. The four normal derivatives at the jet and at $x$ can therefore be independent. Bertini gives smoothness elsewhere. At each step the map of the remaining variety by the linear system has finite fibers off the base locus and image dimension at least two before cutting. The same holds after pulling back to the ordering cover there. Apply \cite[Theorem~1.5]{PS} successively to retain geometric integrality on the open, for both the curve and its ordering cover. There is no curve component supported on the finite base locus.

Complete $\mathcal D$ over $B\cap T$ by normalization to a finite cover $Y\to B$. The maps to $E_i$ extend by properness. Their degrees are uniformly bounded over the good open of the fixed family of cuts. Indeed on the universal open cover the quasi-finite locus of the map to the cut parameters times $E_i$ has bounded geometric fiber sizes by finite type \cite[Tag 03JA]{Stacks}. On each curve a general target value avoids the images of omitted points, constant components and ramification. Its preimages thus count all nonconstant degrees. This fixes an exceptional set $\Sigma_B$ by the movement property before choosing $B$.

For each $\theta$ choose more than $3\nu_\theta$ distinct large odd places of $L$ with specified Frobenius in $G^+$ by Chebotarev, away from both exceptional sets and all bad places. Use disjoint lists. At each prescribe a transverse intersection at a point of the odd test open, with $\gamma$ having three roots there. At each $v\mid2$ prescribe transverse intersections at separate points for all tests of Proposition~\ref{prop:axis}, including a zero prescription. These conditions survive small coefficient perturbations by the implicit function theorem. Weak approximation in the linear systems, with the geometric open conditions, fixes one $B$ and the required opens of $B(L_v)$.

\paragraph{Preserving a trace while filling the dyadic places.}
Let $g_B$ be the genus. Fix an odd $r>2g_B+1$. For each place in $\Sigma_C$ and each local branch at $x$, choose a finite extension of its residue field splitting the roots and both covers at $\gamma(x)$ and making every elliptic coordinate divisible by $2^{n+1}$. Fix a positive even $H$ divisible by all these relative degrees.

We first choose a reduced $A\in |m y|$ over $L$ for arbitrarily large even $m$. At each dyadic completion we want all $m$ points rational, distributed in equal positive proportions among its finitely many designated opens. At the other places of $\Sigma_C$ take all points near $y$ with the behavior of Lemma~\ref{lem:arc}. Here is the local construction. In each open take a fixed number greater than $2g_B+1$ of distinct rational points. Their sum relative to the same number of copies of $y$ has an open neighborhood in the Jacobian consisting of such sums. Indeed the Abel map is submersive there by Riemann--Roch. This neighborhood contains a translate by the sum of an open subgroup. The quotient by that subgroup is finite by compactness. Thus sufficiently divisible multiples of the number of points realize zero relative class by adding copies of the tuple and varying one of them. The points may be made distinct in the same fiber. With at least three tuples an untouched tuple can correct the class while any two coordinates vary independently. This avoids all diagonals and the finitely many forbidden points. Choose $m$ sufficiently divisible for every completion and every prescribed proportion, and approximate the resulting divisors in $|m y|$. In particular $A$ avoids $x,y$ and the boundary.

Consider now the two divisors
\[
 D_\epsilon=A+r y+\epsilon H x,\qquad \epsilon=0,1 .
\]
Their pullback traces differ by $H$ times a fixed nonzero trace if $b\ne0$. Choose one with nonzero trace in that case. Its degree $d_0=m+r+\epsilon H\deg x$ is odd. The two choices of reference divisor avoid any assumption on how the trace of $A$ varies with $m$.

\paragraph{The other local conditions.}
At $\Sigma_B$ require close approximation to $D_\epsilon$ in its complete linear system to preserve the trace. At $\Sigma_C$ simultaneously keep the points of $A$ in their opens, and if $\epsilon=1$ perturb $Hx$ as follows. For each local branch take disjoint orbits in the chosen splitting extension, of full local degree over the ground completion, close to that branch. There are enough by an étale coordinate and avoidance of the finitely many proper subfields. Taking conjugates gives the required total degree by the choice of $H$. Étale continuity and openness of multiples give split fibers with both coordinates divisible by $2^{n+1}$. Restore the divisor class by varying $r y$ arbitrarily close to itself. The degree-$r$ Abel map is a smooth projective bundle locally here, and in each fiber very ampleness lets us avoid all coincidences and boundary points. These correcting points of bounded degree have the properties in Lemma~\ref{lem:arc}. All choices can be made within any required proximity. At places of $\Sigma_B$ outside $\Sigma_C$ a reduced perturbation suffices.

At each odd test place prescribe $\lceil d_0/3\rceil$ simple rational points in its open. The remaining degree is large enough for very ampleness. At each real place the relative class of $D_\epsilon-d_0 y$ is in the identity component of the real Jacobian since $H$ is even. Sums of points on the component of $y$ realize every such class in sufficiently large degree. A tuple with independent evaluations on regular differentials gives an open ball of sums. Sufficiently many copies cover the compact real torus by lifting to its Lie algebra. Pad by $y$ and vary within the fiber as above to obtain distinct points off the boundary. These conditions are open.

Finally require a single closed point with full joint image. Extend the ordering cover by the constant field defining $G^+$, enlarged by the normal closure of any prescribed disjointness field. The result is integral. Incidence with divisors in $|D_\epsilon|$ is a projective bundle over this curve on the open. Over reduced divisors supported there it is finite étale, with degree $d_0$ times the order of the joint group. Hilbert irreducibility with weak approximation \cite[Sections~3.3 and 3.5]{Serre} gives a connected fiber subject to all the opens. Its base point has totally real residue field $k_0$ of degree $d_0$ with the required joint image. The trace over its conjugates is nonzero when required. Select $\lfloor\nu_\theta d_0\rfloor$ test places of $k_0$ from the list for each $\theta$. The chosen embeddings are compatible with the constant field by disjointness.

\paragraph{The second movement.}
Over $k_0$ move infinity on the parameter line into an interval with complex lower fiber at every real place. Such intervals exist by the real branch in the chosen odd triple. Use approximation, avoiding every marked and reference value. Fix a finite set of places containing the selected tests, all places over $\Sigma_C$, the small residue fields, and the exceptions to good reduction of all marked data. Take a totally real extension $k/k_0$ of large odd degree $I$. Split all designated odd and all dyadic places completely, and take a single unramified extension of degree $I$ at each remaining odd place in this set. Approximation of separable monic polynomials realizes the local algebras, with distinct factors for repeated copies. At another place splitting completely in the entire joint normal field impose irreducible reduction. This ensures the degree and preserves joint disjointness, since the polynomial stays irreducible there over the joint field. Take $S_0$ above the fixed set. Let $m$ grow and then $I$ sufficiently fast relative to the size of each such set. Then $D_0=d_0 I$ gives the asserted asymptotics.

Over $\Sigma_C$ keep the cubic sufficiently close to the transported $\gamma$ for the movement property on $C\to\PP^1$ and for the local prescriptions. At the selected odd tests use the assigned opens. At all other finite places of $S_0$ one may work near the chosen A triple. Over each root field perturb its ramification point on $D$ and project to the line. Both sheets approach that point and have the same squareclass by étaleness of the upper cover there. Taking conjugates gives a separable cubic with the required properties. All cubics on the line are linearly equivalent. Consequently any final cubic meeting these opens has the same trace over $k$ as $\gamma$, which is nonzero when required by the trace over $k_0/L$. This proves the proposition.
\end{proof}

\section{Selmer dimensions and the local obstruction}\label{s:descent}

Use a pencil and the local conditions of Proposition~\ref{prop:setup}. Write $F=k(t)$ for a totally real cubic preserving the joint image, satisfying the finite opens and with all real conjugates of $t$ near infinity. At the primes of $F$ outside $S_0$ lying over collisions with marks, assume intersection length one. We call these A or B hits according to the mark. We will require two distinguished hits, called tails, per \emph{closed} mark, at primes split on both binary planes. All other hits are called earlier hits. The cubic input furnishing these specializations is made precise in Section~\ref{s:tuning}.

The lower field $K/F$ is CM and disjoint from the binary torsion field over $F$, since it ramifies at an A tail. Let $A_i=E_i^s$ over $K$ and let $P_i$ be the points from the fiber, well defined up to the simultaneous choice of sign. For a place $w$ of $F$ set
\[
 X_{i,w}=\res^{-1}\left(\prod_{u\mid w}\mK^s_i(K_u)\right)
       \subset H^1(F_w,V_i),\qquad
 Y_{i,w}=X_{i,w}^{\perp}.
\]
Write $X_i,Y_i$ for the corresponding global groups. The superscript $0$ on either group means that all tail conditions have temporarily been replaced by the unramified condition.

\subsection{Local conditions and parity}

For good odd $w$ write $g$ for Frobenius. A class has inertia value $z_w\in V_i^g$ on the generator of the order-two quotient of tame inertia. The kernel of $z_w$ is the unramified space $(V_i)_g$ under evaluation at Frobenius. Pairing an unramified class of value $v$ against $x$ gives $\langle v,z_w(x)\rangle$. The unramified classes are the Kummer image for any unramified twist, also at higher levels by étale division and the local index. For a ramified twist $\sigma$, write $D_i^\sigma(e)$ for the binary boundary of $e\in V_i^g$. These classes exhaust the image and
\[
 D_i^\sigma(e)=D_i^1(e)+\chi_\sigma e,\qquad z_w(D_i^\sigma(e))=e ,
\]
where $\chi_\sigma$ is the binary character. Indeed the reduction of an untwisted point is fixed by inertia and equals its negative. Subtract the unique torsion lift to reduce to the formal group, on which division by two is unique and commutes with twisted descent. Computing the boundary on a half of the label gives the formula.

Put $c_i=\cor_{K/F}\kappa_i^s(P_i)$ and $c_i(T)=\cor_{K/F}\kappa_i^s(T)$ for $T\in V_i^G$. At good odd places off $S_0$ the rules are
\[
\begin{array}{c|cc|cc}
 & X_{i,w}&Y_{i,w}& z_w(c_i)&z_w(c_i(T))\\ \hline
\text{no hit}& \ur&\ur&0&0\\
\text{A}& H^1&0&0&0\\
\text{B with label }e\in S_j&0&H^1&\delta_{ij}e&T .
\end{array}
\]
At an A hit the ramified lower extension kills the inertia value and the upper cover is unramified. At a B hit the unique ramified upper point distinguishes one sheet, so the lower algebra splits and the two graph conditions have zero intersection. This gives the table as in \mycite{Section~12.2}. At finite places over $S_0$ both conditions are the same Kummer space for the common twist. At an odd test $c_i=D_i^\sigma(b_i)$, and at a designated dyadic place it is the sum of the two local Kummer classes, which may be nonzero. At infinity $X$ is full and $Y$ is zero.

The restriction sequence is exact through the middle terms
\begin{equation}\label{eq:res}
 0\longrightarrow V_i^G\xrightarrow{\chi_K}
 X_i\xrightarrow{\res}\Sel_2(A_i/K)\xrightarrow{\cor}Y_i.
\end{equation}
Here the first map multiplies a vector by the character of $K/F$. This follows from diagonal inclusion and addition on the induced module, Shapiro's lemma and adjointness of corestriction to restriction. The local image under corestriction is the annihilator of the inverse image under restriction by self-duality of Kummer conditions.

By the global Euler formula for dual Selmer structures \cite{Milne},
\begin{equation}\label{eq:par}
 \chi_i:=\dim X_i-\dim Y_i
 =\#\{w\mid\infty: V_i\text{ split at }w\}
  +\sum_{\mathrm A}\dim V_i^{g_w}-\sum_{\mathrm B}\dim V_i^{g_w}
 \equiv 1\pmod2 .
\end{equation}
Indeed the dyadic terms sum to $[F:\Q]$ and the real terms are $0$ or $-1$ according as the action is trivial or a transposition. For parity, pair the sign of the permutation of $S_i$ with $\delta N_{K/F}s$ by Hilbert reciprocity, where $K=F(\sqrt\delta)$. The squareclass is negative at infinity, trivial at finite places over $S_0$, and elsewhere has odd valuation exactly at hits. At these latter places the sign is unramified and equals $\dim V_i^{g_w}\bmod2$ in additive notation. Thus the parity is $[F:\Q]\bmod2$. This check allows different real signatures for the two planes.

\subsection{A criterion using both kinds of tests}

Let $\mA,\mB$ denote the sets of respective tails. Put $a=2|\mA|=8$ and $b_0=2|\mB|$, four times the number of closed B marks. Evaluations at these sets record unramified Frobenius values, each in a full plane. For $h=1$ and $j\ne i$ define $J_i$ on $X_i^0$ by
\begin{align}
 J_i(x)={}&\sum_{w\ {\rm odd\ test}}
 \langle z_w(x),\Delta_{A_{ij}}(g_w)b_j(w)\rangle\notag\\
 &+\sum_{w\ {\rm designated\ dyadic}}
 \big(x_w,\eta_{A_{ij},F_w}(P_{j,w}^{(1)}+P_{j,w}^{(2)})\big)_w .
 \label{eq:J}
\end{align}
Each sum uses places of $F$, thus three terms per split cubic over $k$. Superscripts denote sheets. In the first sum the formula for $\Delta$ uses the chosen coordinates and the actual Frobenius, which need only fix the label. Changing the lift of $A_{ij}$ by $2^n$ times a matrix changes its value on the label by a coboundary. The pairing therefore has the asserted meaning even when the plane is nonsplit.

\begin{proposition}\label{prop:criterion}
Suppose $X_i^0=U_i,\ Y_i^0=W_i$ have dimensions $b_0-d_i-1,\ a-d_i$. Assume $U_i$ vanishes at finite places over $S_0$ except the odd and designated dyadic tests. Require $\ev_{\mA}$ to be injective on $W_i$, and $\ev_{\mB}$ on $U_i$ to be injective after adjoining $J_i$ if $h=1$. Then
\begin{align*}
 \dim X_i&=d_i+h,&\quad \dim Y_i&=d_i+1+h,\\
 \rank A_i(K)&=1,& \Sha(A_i/K)[2^\infty]&\simeq(\Z/2^{n-1}\Z)^{2h}.
\end{align*}
The point $P_i$ generates a subgroup of odd index modulo torsion.
\end{proposition}

\begin{proof}
Restoring $\mA$ kills the dual group and raises the Euler difference by $a$. The new first group is $U_i\oplus\chi_K V_i^G$ by dimensions, since inertia at an A tail separates the new summand. Restoring $\mB$ lowers the difference by $b_0$, leaves the character summand intact, and cuts $U_i$ down to its evaluation kernel of dimension $p_i\le h$. Thus $\dim X_i=d_i+p_i$, $\dim Y_i=d_i+1+p_i$.

For linked planes form the global cohomology class
\[
 \widetilde u=(A_{ij})_*\kappa^s_{j,n}(P_j),\qquad
 u=[2]_*\widetilde u\in H^1(K,A_i[2^{n-1}]).
\]
We verify that $u$ is Selmer. At designated dyadic places this is exactly \eqref{eq:height}. At complex places and good odd places with unramified twist the top class is already Kummer. In all other cases the source point agrees with a two-torsion label $e$ modulo $2^n$ multiples. For $e'$ lifting $e$ to the Tate module its top Kummer cocycle on the twist is
\[
 \gamma\longmapsto \tfrac12(\epsilon_s(\gamma)\rho_j(\gamma)-1)e'
                \pmod {2^n},
\]
with $\epsilon_s$ the sign-valued character. Subtracting the target boundary computed on $A_{ij}e'$ leaves the image of a binary cocycle. Its value at $\gamma$ is $\Delta_{A_{ij}}(\gamma)e$ in the binary module, since the sign disappears. Reduction one level kills it. At good odd places this error is unramified.

Now $c_i(T), c_i$ and, if linked, $(f_{ij})_*c_j$, are corestrictions from the binary Selmer group, the last by reduction of $u$. They have joint dimension $d_i+1+h$. Indeed a relation has inertia equations $T+\epsilon e=0$ on all $e\in S_i$, then $T+f(e)=0$ on all $e\in S_j$ with $f$ zero or the compatible map. The tails meet all orbits and the equations are equivariant. This forces $T,\epsilon,f$ all zero. Therefore $p_i=h$ and \eqref{eq:res} gives
$\dim\Sel_2(A_i/K)=d_i+1+2h$.
Inertia on the ramified sheet at a B tail acts by $-1$ on the twisted module, so $A_i(K)[2^\infty]=V_i^G$. Independence shows that $P_i$ has nonzero reduction in the free quotient modulo two. Thus
\[
 \rank A_i(K)+\dim\Sha(A_i/K)[2]=1+2h .
\]
This proves the assertion for $h=0$.

Take $h=1$ and choose $x$ in the one-dimensional evaluation kernel on $U_i$, with $J_i(x)=1$. Then $\res x$ is Selmer. At each place of $K$ let $\xi$ be the binary class of the local error of $\widetilde u$ modulo Kummer classes, as in \eqref{eq:xi}. Pair these errors with $\res x$ and sum. Above the designated dyadic places this gives the second sum of \eqref{eq:J}. At an odd test the two label errors add to the unramified value on $b_j$, giving the first sum. At other finite places over $S_0$ the localizations of $x$ vanish. At every B hit they vanish by the final conditions. At the remaining places the errors are zero. The total is therefore one. A Selmer lift of $u$ would differ from $\widetilde u$ by the image of a global binary class with localizations equal to $\xi$ modulo Kummer. Self-annihilation and global reciprocity would make the total zero.

The image $y$ of $u$ in $\Sha$ consequently has no half. A half would be killed by $2^n$ and could be lifted to the Selmer group there, then corrected by a point since reduction on point quotients is surjective. The $2$-primary group is a sum of a divisible group and a finite group by duality for cofinitely generated $\Z_2$-modules. The latter is nonzero and has a perfect alternating Cassels--Tate pairing \cite[Chapter~I, Theorem~6.26]{Milne}, \cite[Corollary~7]{PoonenStoll}. Thus it accounts for at least two binary dimensions. The rank is positive, leaving exactly two, so the rank is one, the divisible group is zero, and the finite group consists of two equal cyclic factors. Reduction of $u$ to level one is independent of the point and torsion classes by the corestriction calculation. They now span the Kummer image. Hence $2^{n-2}y\ne0$ and $y$ has order $2^{n-1}$. In two equal cyclic factors an element without a half has maximal order. This identifies both factors and finishes the proof.
\end{proof}

\section{Realizing the simultaneous evaluations}\label{s:tuning}

We use \mycite{Theorem~16.1} as an arithmetic input, including its uniformity in successive requests. For clarity, the form needed here is the following. The ground field $k$ is fixed and totally real. Each closed mark $m$ has degree at most three. Specify a finite quotient $\Lambda_m$ over $k_m=k(m)$, a disjointness field and a list of binary modules of dimension at most two. Fix local cubics and precision at a set of finite places $S_f$ as in that theorem. Off $S_f$ the marks are integral and distinct on reduction, $\Lambda_m^{\Ab}$ is unramified and residue cardinalities exceed $4\sum_m[k_m:k]+10$. Put $S=S_f\cup S_\infty$. Write $R$ for the large real parameter in the theorem.

\begin{enumerate}
\item First one obtains totally real cubic fields $F/k$ of unbounded discriminant, with normal closures disjoint from the fixed field and $\dim H^1_S(F,V)=O_k(\log R)$ for each listed module. The subscript allows ramification only above $S$.
\item Over a chosen field one can successively specify up to $(\log R)^2$ degree-one hits by prescribing Frobenius elements fixing a chosen branch. The Galois extensions over $F$ used for these requests must have absolute degree at most $\exp((\log R)^2)$ and the sum of logarithms of rational primes below their relative ramification must be at most $R^3$. The chosen rational primes are distinct, of size $\asymp\exp(R^{1/4})$.
\item Finally choose two Frobenius classes per closed mark in $\Lambda_m$. The product in the abelianization must equal
\begin{equation}\label{eq:rec}
 \zeta_m=
 \left(\prod_{v\in S}\prod_{\mathfrak p\mid v}
 \operatorname{Art}_{\mathfrak p}(P_v(m))
 \prod_{\mathfrak p\in\mathcal H_m}
 \operatorname{Art}_{\mathfrak p}(\varpi_{\mathfrak p})\right)^{-1},
\end{equation}
where $P_v$ is the prescribed local polynomial, the real value has sign opposite to its leading sign, $\mathcal H_m$ records the places of $k_m$ from the successive requests and reciprocity is arithmetic. A translate of a primitive element then realizes all prescriptions, with just these two additional simple hits per mark off $S$, and all real roots arbitrarily far to the right as $R$ grows. The number of such translates with disjoint rational primes under their tails tends to infinity for the request sizes below.
\end{enumerate}

This input over $k$ is the same one used over the auxiliary field in \cite{ATC}. We give the descent argument to check that its hypotheses and all its constraints survive the new dyadic prescriptions. The part that changes the dimension count is the identification of the forced relations in \eqref{eq:row} below.

\subsection{The constraints on the final two primes}

Use abstract spaces $U_i,W_i$ of the dimensions in Proposition~\ref{prop:criterion}. In the linked case use just one pair of spaces on the identified planes. Index the independent inputs by $\mathcal I=\{1\}$ in that case and $\mathcal I=\{1,2\}$ otherwise. We will realize their bases in $H^1(k,V_i)$ so that evaluation on the subgroup fixing the planes and all marks surjects onto
\[
 \mM=\bigoplus_{i\in\mathcal I}
 \big(\Hom(U_i,V_i)\oplus\Hom(W_i,V_i)\big).
\]
Choose linear cocycle representatives. Let $G_m$ be the image of $G_{k_m}$ on the planes. Thus $G_m=G$ for an A mark and is the stabilizer of the label for a B mark. Take the joint quotient given by the cocycles and planes over $k_m$. The stated surjectivity gives
\[
 \Lambda_m=\mM\rtimes G_m,\qquad
 \Lambda_m^{\Ab}=\mM_{G_m}\oplus G_m^{\Ab}.
\]
Impose disjointness in the first step from the joint normal field of these data, all marks, $G^+$ and any fixed auxiliary field. The surjection persists over $F$.

Suppose for now that after the successive requests we have
\begin{equation}\label{eq:base}
 X_i^0=U_i,\qquad Y_i^0=W_i,\qquad
 \zeta_m\mapsto1\quad\text{in }G_m^{\Ab}\quad\text{for every }m.
\end{equation}
Use two elements of $\mM$ at $m$, whose sum in coinvariants is prescribed. We may evaluate on actual representatives by the choice of prolongation over the branch, since the hits have residue degree one and the fixed Galois data are unramified there. The only constraints on the two evaluation vectors for each input at that mark are their sum in $(V_i)_{G_m}$. The blocks of $\mM$ are independent. By the Weil pairing the constrained rows on the evaluation target are tests by vectors of $V_i^{G_m}$ on both copies. Equivalently they are equivariant functions of the geometric marks.

For $\mA$ the functions are constants on each triple in $V_i^G$. For $\mB$ the functions on a triple $S_j$ are uniquely $e\mapsto u+f(e)$ for $u\in V_i^G$, $f\in\Hom_G(V_j,V_i)$. Indeed the sum of the three values is $u$ and the residual values sum to zero. For each $u$ the two constant rows agree. To see this on $W_i$, pair the binary character $\langle x,u\rangle$ with $\chi_K$ by reciprocity over $F$. At earlier A hits $x$ is locally zero, at B hits and finite places over $S_0$ the lower cover splits, and at infinity $x=0$. At A tails this gives precisely the sum of the two rows. On $U_i$ use the character of $N_{K/F}s$ instead. At A hits an unramified squareclass upstairs descends from an unramified squareclass, so the norm is a square. At finite places over $S_0$ both sheets have the same twist, and at infinity the norm is positive. Earlier B hits give zero by the conditions. The odd valuations at B tails give the asserted relation.

On $U_i$, for the map row supported on $S_j$, pair $x$ with $f_*c_j$ over $F$. The B tail contributions are the row values by the inertia table. The earlier B hits give zero, at A hits $c_j=0$ locally by \eqref{eq:res}, and away from $S_0$ and the hits both inputs are unramified. The bases are chosen zero at infinity and over the unused places of $S_0$. Hence
\begin{align}
 R_{j,f}(x)={}&\sum_{w\ {\rm odd\ test}} (x_w,f_*D_j^\sigma(b_j(w)))_w\notag\\
 &+\sum_{w\ {\rm designated\ dyadic}}
 (x_w,f_*\kappa_j(P_{j,w}^{(1)}+P_{j,w}^{(2)}))_w .
 \label{eq:row}
\end{align}
The second sum is the additional term compared to \mycite{Lemma~13.1}. The equation holds for any preliminary completion with split tails. Its left side is already fixed by \eqref{eq:rec}. Every compatible map gives the zero row.

\begin{lemma}\label{lem:rows}
One can choose paired local prescriptions for the input bases and, after realizing the classes, units multiplying some local cubics, all before the cubic field is chosen, such that \eqref{eq:base} suffices for the conditions of Proposition~\ref{prop:criterion}.
\end{lemma}

\begin{proof}
At a pair of odd test places with the same $g$, prescribe graph classes for one basis vector of $U_i$ with the same ramified component $z$ at both. Take $g$ trivial on $V_i,V_j$, and vary only the label on $S_j$. Subtract the Kummer class $D_i^\sigma(f b_j)$ in \eqref{eq:row}. This leaves an unramified difference independent of the twisting character. Halving the torsion labels gives the pair contribution
\[
 \langle z,T_f(g)(b_j+b'_j)\rangle.
\]
Every difference occurs, and the other triple can be kept fixed since a $2$-element fixes at least one label. Its contributions cancel even if it only fixes that label, since the unramified difference is computed on the same Frobenius. For $i=j$ one needs splitting on $V_i$ alone. At a pair of designated dyadic places with the same completion, prescribe the same Kummer class $x$ on the input. Use the $j$-axis prescription $P$ at one place and the zero prescription at the other. The contribution is $(x,f_*\kappa_j(P))$. In both cases each of the three roots contributes identically, hence their sum gives one copy.

For $h=1$ identify the two targets via $f_{12}$. This respects the Weil pairing, the Kummer spaces on the designated completions and the two odd graphs. The map rows on a fixed source triple therefore agree under this identification. Varying the source label or point on axis $j$ changes $J_i$ for $i\ne j$ by exactly the appended coordinate of Lemma~\ref{lem:test}, and leaves $J_j$ unchanged. Its other terms cancel on the pair. Thus for each source we can set the complementary map rows arbitrarily and, when present, prescribe the opposite extra row independently. Prescribe one common extra row on the identified inputs. This argument uses no bound on the dimension of weak maps. Assign separate pairs per basis element and summand. All unspecified inputs at the pairs are zero.

Write $r_i=\sum_j\dim\Hom_G(V_j,V_i)$. Keeping one set of constants and a complement to the compatible maps, the numbers of rows are
\[
\begin{array}{c|ccc|c}
 &\text{free}&\text{kept constraints}&\text{extra}&\text{total}\\ \hline
 W_i&a-2d_i&d_i&0&a-d_i\\
 U_i&b_0-2d_i-r_i&d_i+r_i-1-h&h&b_0-d_i-1 .
\end{array}
\]
Here the compatible dimensions sum to $1+h$ by Proposition~\ref{prop:compat}. Plan independent functionals for all kept rows and the extra row, using the preceding prescriptions for the map and extra rows.

For the constant rows take two additional good places per basis vector, split on both planes and all marks. Prescribe successive basis vectors of $V_i$ as ramified components for this input, with all others locally zero. Use three rational roots making A hits for a $U_i$ input, B hits for a $W_i$ input. This allows the prescribed classes by the local table. To compute each constant row evaluate the corresponding character on the products \eqref{eq:rec} for the chosen triple. The requested hit terms there vanish whenever \eqref{eq:base} holds, since the relevant input then vanishes at each such hit. Thus only the initial local products matter. Multiplying a local polynomial at one of the extra places by a nonsquare unit keeps all roots and changes the sum on the triple by three copies of the evaluation on its local Artin symbol. This evaluates the chosen ramified component against $u$ by local reciprocity. The two changes span $(V_i^G)^{\vee}$, so the constant rows can be assigned independently before the first step. The map rows retain \eqref{eq:row}. Free rows can now complete the two bases of duals, as the dimensions show. Lifting the prescribed sums in each block of $\mM$ realizes these rows, filling unused blocks arbitrarily subject to their own sums.
\end{proof}

\subsection{Global inputs and the initial requests}

\begin{proposition}\label{prop:base}
For sufficiently large $D_0$ in Proposition~\ref{prop:setup}, the prescriptions of Lemma~\ref{lem:rows} can be realized with surjective evaluation on the subgroup fixing the marks and planes. One can then attain \eqref{eq:base} on each sufficiently late cubic supplied by the arithmetic input.
\end{proposition}

\begin{proof}
We follow the three steps of \mycite{Proposition~14.1}, with a new estimate at mixed real signatures. We include the counts because the field $k$ must be chosen before the number of requests is known.

\paragraph{Prescribing the input classes.}
Keep the disjoint pairs already chosen. For each input basis vector, at fresh pairs of identical odd type split on its source plane prescribe both basis vectors in turn as ramified components, one vector per pair. Do this for every such type. At fresh dyadic pairs over each $L_v$ prescribe each basis element of the Kummer space in turn, with zero point prescription on both axes. These added tests cancel in \eqref{eq:row} and \eqref{eq:J}. Use separate places for distinct input basis vectors, taking all other localizations there zero. The number of places needed is bounded independently of $D_0$ with $L$ and the curves fixed. Require zero at the remaining places of $S_0$. At additional odd primes splitting on the marks and planes require unramified tuples of Frobenius values giving a basis of $\mM$, with local cubics avoiding all marks. Such primes exist by Chebotarev. Include also the separate places for the constant rows. At all prescribed places the nonzero supports of $U$ and $W$ are disjoint.

We recall the precise duality calculation. For a finite Galois field $H/k$ splitting $V_i$, fix localizations on a finite set containing infinity, two and all ramification of $H$. A global class with those localizations and additional ramification only at primes split in $H$ exists if the sum of local pairings is zero against every class inflated from $\Gal(H/k)$ on the dual module. Indeed for a finite list of additional split primes the annihilator of the localization image consists by Poitou--Tate duality of the original dual classes unramified outside the set and zero at those primes. Intersect over all split primes. A class nonzero on $G_H$ is detected at such a prime by Chebotarev applied to its cocycle field. Finiteness of the original dual group with restricted ramification makes a finite list sufficient. This is \mycite{Lemma~14.2}.

For $U$ take $H$ to be the joint plane field over $k$. Inflated classes are zero at the auxiliary split places. At the odd pairs their unramified evaluations agree and the ramified inputs coincide. At dyadic pairs the classes agree because the representation of $G_k$ surjects onto $G$ and the two embeddings restrict to the same completion of $L$. Thus both sums cancel. The resulting cocycles together with the planes give the full semidirect product with translation group $\mM_U=\bigoplus_{i\in\mathcal I}\Hom(U_i,V_i)$ by the unramified basis tuples. For $W$ take this larger field and prescribe zero also at the added ramification of $U$. Any inflated dual class restricts on $\mM_U$ to a $G$-map. Subtracting the corresponding images of the $U$ basis classes leaves a class from $G$. The subtracted terms pair to zero by disjoint supports. This proves existence for $W$ with its extra ramification split in the entire $U$ field. The unramified basis tuples fixing the marks give the required joint surjection.

At extra ramification of $U$ require three A hits. If no branch of an A triple is rational locally, it is an unramified cubic orbit and one can translate all three branches by a uniformizer. Otherwise use three distinct perturbations of a rational branch of valuation one relative to it. At extra ramification of $W$ the B labels are split and the $U$ localizations zero, so use three B hits. At the remaining extra places choose roots avoiding the marks. This fixes $S_f$ and, after the constant adjustments, the local polynomials and the necessary precision. We include all ramification of the fixed data and use the modules $V_1,V_2,\F_2$ in the cubic input. The twelve geometric marks have closed degrees at most three, and $100>4\cdot12+10$. All hypotheses before the first step hold. On each cubic $F$, restriction preserves the inputs by disjointness, and $U_i\subset X_i^0,\ W_i\subset Y_i^0$ before the requests. The linked identification respects the conditions on all designated places. Elsewhere the unused localizations in $S_0$ are zero.

\paragraph{Balancing the two Euler differences.}
In this proof write $X_i,Y_i$ for the groups with the tails omitted. We change the unramified conditions at requested hits as they are chosen. Every $g\in G$ can be lifted fixing a chosen A branch, and for B one needs exactly that it fix its label. By the joint surjection one may cancel all input cocycles without moving any branch. Start with one A and one B hit of this kind for every $2$-element of $G$. These will detect inflation from $G$. At most one further request per closed mark makes the image of \eqref{eq:rec} in $G_m^{\Ab}$ trivial, by using an element over the required abelian class. All these hits preserve the input inclusions.

A temporary completion with split tails now exists by taking any lifts of the coinvariant sums. By \eqref{eq:par} both current differences are odd since deleting split tails changes them by even numbers. They agree for isomorphic binary planes. We require
\begin{equation}\label{eq:balance}
 \dim X_i-\dim Y_i=b_0-a-1.
\end{equation}
An A hit adds $\dim V_i^g$ and a B hit subtracts it. If the planes are nonisomorphic and one is simple, there is a three-cycle on this plane acting trivially on the other. Otherwise projection to the other image would have kernel with trivial image on the simple plane, since every nontrivial normal subgroup of its image contains a three-cycle. This would make the simple image a quotient of the other, forcing an isomorphism of the binary representations by the subgroups of $\mathfrak S_3$. Use a cycle and its inverse or three copies of the cycle at the same branch. Both preserve the abelian product, and we can change the difference of the two Euler numbers by $\pm4,\pm6$. For B choose the branch on the fixed plane. If both planes are reducible and nonisomorphic, their signs are different. A transposition on one alone, used twice at the same branch, gives either change by two. Once the numbers agree use identity hits for any common even change.

These operations cost $O_k(1)$ requests. We need a more precise bound on transpositions when $k$ itself varies. The first requests and all abelian adjustments cost $O(1)$ since $|G|\le36$. Every hit in the fixed local polynomials outside $S_0$ splits on both planes. Thus the difference for reducible planes has absolute value at most $3[k:\Q]+O(1)$ by \eqref{eq:par}. The transposition correction uses at most that many hits. On a full plane or a tied two-vertex plane there is no such cost in the line estimate below. Indeed in the tied case the real action is trivial at all embeddings, so if only one plane has mixed or nonsplit real action take the correcting transpositions on that plane. To justify the choice, when both characters are nontrivial and distinct their two signs surject onto the product. When both have only split real actions the required correction is $O(1)$.

\paragraph{Kernels on the two normal subgroups.}
Let $\Gamma_U,\Gamma_W$ be the respective kernels of the maps recording the planes and all $U$ or all $W$ values over $F$. They are normal of absolutely bounded index. As long as the input inclusions are kept,
\begin{equation}\label{eq:kernels}
 \ker(X_i\to\Hom(\Gamma_U,V_i))=U_i,\qquad
 \ker(Y_i\to\Hom(\Gamma_W,V_i))=W_i.
\end{equation}
Indeed subtract images of the input basis classes by $G$-maps from an inflated class, as in the second duality application. At the B tests for $X$ or the A tests for $Y$ the remaining cocycle from $G$ takes each $2$-element $g$ into $(g-1)V_i$. Its restriction to the kernel of $G\to G_i\subset\mathrm{GL}(V_i)$ is a homomorphism, zero since it vanishes on all $2$-elements. Finally $H^1(G_i,V_i)=0$ by the same permutation basis argument as for \eqref{eq:comm}. The subtracted maps must separately preserve the test conditions, since the basis vectors have dedicated places with the other inputs zero. At odd places split on source and target we used every ramified component, forcing \eqref{eq:comm} to vanish. At each $L_v$ the dedicated tests span the Kummer space. Hence all these maps are compatible and Proposition~\ref{prop:compat} proves \eqref{eq:kernels}.

\paragraph{The estimate uniform in the cubic.}
Take a sum $V$ of at most two copies of each $V_i$ and a $G$-submodule $J\subset V$. Pull the product of the $Y$ conditions back to $J$. Write $e(J)=\sum_w e_{F_w}(J)$ at \eqref{eq:balance}. Group the two targets together if linked and identify them by the compatible isomorphism. Call $J$ standard if it is, separately in each group, the common plane tensored with a subspace of its multiplicity space, with direct sum over the groups. We claim
\begin{equation}\label{eq:loss}
 e(J)\longrightarrow-\infty\qquad(J\text{ nonstandard})
\end{equation}
uniformly as $D_0\to\infty$.

For a stable line $l$ the full plane has bounded $e(V_i)=a-b_0+1$ by duality and \eqref{eq:balance}. Divide $e(l)-e(V_i)/2$ by $D_0$. Designated dyadic and odd tests give
\[
 3 B_2(l)+3\sum_\theta\nu_\theta\beta_\theta(l)+o(1).
\]
The unused dyadic degree is $o(D_0)$ and the unused odd places of $S_0$ number $o(D_0)$. The local dimensions are bounded by a constant times the absolute local degree at two and by a constant at odd places. At ordinary unramified places and split hits the difference is zero. At real places $Y$ is zero and the difference is either zero or $-1/2$. At a transposition hit the difference is at most $1/2$ by the full or zero conditions. Thus a plane from an untied edge incurs at most $3d/2+o(1)$ more after division, covered by the $-10d$ margin in Lemma~\ref{lem:weights}. On each other reducible plane the positive remainder is $o(1)$ by the preceding choice of transpositions. This proves strict negative linear growth for every line.

Project $J$ onto successive copies, passing to the kernel after each step. The sum of the Euler contributions of the image modules bounds $e(J)$ above, by projecting allowed cocycles and subtracting coefficient dimensions. A line among these images suffices. Otherwise $J$ is a graph over the copies with full image by injectivity and dimension. If nonstandard it has a matrix entry which is not compatible. At a test witnessing failure, with the other source cocycles zero, projection of allowed graph cocycles loses at least one dimension relative to the full sources. For a failure of weakness this uses a common split Frobenius and the graph formula in Section~\ref{s:descent}. For a local failure it uses an unchanged completion $L_v$. Each witness recurs with positive frequency. This proves \eqref{eq:loss}, since only a bounded number of submodules are involved.

\paragraph{Elimination and simultaneous evaluation.}
We detail how the estimate is used. For each $J$ above consider the dual Selmer structure on $J^*=\Hom(J,\mu_2)$. Its initial dimension is $O_k(\log R)$. Off $S$ and the $O_k(1)$ previous hits the modules are unramified with unramified conditions, since inertia acts trivially. The composition factors are simple planes or the trivial line. The first step of the cubic input bounds cohomology for these, and localization permits the extra hits at bounded cost. The bounds add along a composition series since a lift from a submodule is still unramified at a place of trivial inertia action where its image is unramified.

While some dual class restricts nontrivially to $\Gamma_U$, request a B hit detecting it there. Such a Frobenius fixes both planes, all B labels and all $U$ values in the sense of zero evaluation. At that place all $J$ conditions become full and the dual conditions zero. The sum of dual dimensions decreases. After $N=O_k(\log R)$ hits, adding one if necessary to make $N\ge1$, all dual classes inflate from a quotient of absolutely bounded order. Their dimensions are bounded by an absolute constant. In particular $X_i=U_i$ by \eqref{eq:kernels} with $J=V_i$, and $\dim(Y_i/W_i)=2N$ by the Euler difference.

Put $Q_i=Y_i/W_i\subset\Hom(\Gamma_W,V_i)$ using \eqref{eq:kernels}. For any tuple with at most two entries from each $Q_i$, write $J$ for its joint image on $\Gamma_W$. The cocycle identity makes this a $G$-submodule. The number of such tuples of a given shape with image $J$ is at most
\begin{equation}\label{eq:count}
 2^{C+e(J)+N\dim J}
\end{equation}
for an absolute $C$. In fact the image of a lifted tuple in $H^1(F,V/J)$ inflates from the bounded quotient by $\Gamma_W$. Two tuples with the same projection differ by the image of a class on $J$ with the inverse-image conditions. The Euler formula bounds that Selmer dimension by $e(J)+N\dim J+O(1)$, since each new B hit contributed $\dim J$ and the dual and invariant dimensions are bounded.

Take $N-1$ independent uniform evaluations on a common finite quotient of $\Gamma_W$ through which the two spaces factor. The expected number of surviving nonstandard tuples is bounded by
\[
 \sum_{V,J\ \mathrm{nonstandard}}2^{C+e(J)+\dim J}
\]
by \eqref{eq:count}, since their survival probabilities are $2^{-(N-1)\dim J}$. By \eqref{eq:loss} take $D_0$ large enough for this bound to be $\le\varepsilon=1/100$ uniformly. Each surviving space has dimension at least two. Its expected size is at most $1+4+\varepsilon$, since any nonzero single entry of standard image is onto. A dimension of at least three costs at least four beyond the minimum size. The probability of such an excess on either plane or of a surviving nonstandard tuple is at most $(1+\varepsilon)/2+\varepsilon<1$.

Choose evaluations avoiding both events. The two surviving bases have standard joint image. In each group its multiplicity subspace projects onto the two coordinates of every basis, since a linear relation would make the two homomorphisms dependent. Choose in this subspace two vectors projecting to a basis in every block. At each step avoid the inverse images of the current spans, a union of at most two proper subspaces. Using these vectors as the two rows in plane coordinates gives one last evaluation killing both kernels. This is the binary case of \mycite{Lemma~14.5}.

Lift the $N$ evaluations to $\Gamma_W$, cubing any lift that cycles the chosen A triple. Cubing preserves the binary values. Request A hits on fixed branches for the resulting elements. They impose precisely these evaluations on $Y_i$ and preserve $W_i$. Thus $Y_i=W_i$, and the restored Euler numbers force $X_i=U_i$. All $2N$ new elements split on both planes, so \eqref{eq:base} holds.

The successive requests used $O_k(\log R)$ primes. Each needs at most the fixed fields and $O_k(\log R)$ bounded-dimensional cocycles, one dual class for an individual B hit or bases for the simultaneous A hits. Over the plane field their restrictions are homomorphisms. The resulting absolute degrees are $R^{O_k(1)}$. The sum of the logarithms of rational primes below ramification is $O_k(R+R^{1/4}\log R)$, even counting the cubic discriminant by the first step of \mycite{Theorem~16.1}. These meet all the bounds in the second step. For the third step the fixed modulus times the squares of requested primes has logarithm $O_k(R^{1/4}\log R)=o(\sqrt R)$, which gives the asserted multiplicity of translates. This proves the proposition.
\end{proof}

\subsection{The two fields of the twists}\label{s:twists}

Put $M=K(\sqrt s,\sqrt{s'})$, where $s'$ is the conjugate of $s$ over $F$. At a B tail only one of the two local squareclasses ramifies. Hence the two classes are independent over $K$ and $\Gal(M/F)$ is the signed permutation group of two axes, dihedral of order eight. The stabilizer of the first axis fixes $K$ and acts on the axis by the character of $s$. The stabilizer of a diagonal fixes $K^+=F(\sqrt{N_{K/F}s})$, totally real, and acts on it by a character $s^+$. The rotations fix the third field $J=F(\sqrt{\delta N_{K/F}s})$, CM. Over the bad and dyadic places all these characters split. The twisted elliptic curves on the diagonals are denoted $A_i^+=(E_i|_{K^+})^{s^+}$.

\begin{corollary}\label{cor:twist}
Both pairs have rank one over their respective fields. For the chosen representatives the two Tate--Shafarevich groups for each $i$ are isomorphic as abstract groups and their $2$-primary group is $(\Z/2^{n-1}\Z)^{2h}$. For every fixed positive integer $m$, infinitely many $F/k$ admit $m$ such dihedral extensions jointly disjoint over $F$.
\end{corollary}

\begin{proof}
Propositions~\ref{prop:base} and \ref{prop:criterion} give the assertion on the axes. We spell out the comparison from \mycite{Theorem~15.1} to distinguish the inputs it needs. Between the two Weil restrictions $B,B^+$ to $F$ use
\[
 H=\begin{pmatrix}1&1\\1&-1\end{pmatrix}
\]
in either direction. This gives isogenies $\phi:B\to B^+$ and $\psi:B^+\to B$ with composites doubling. In particular the ranks agree and the odd-primary groups agree by Shapiro. Both kernels are copies of the diagonal plane $V_i$. The $\phi$-Selmer group is $X_i$ since the coefficient inclusion on two-torsion induces restriction, and the $\psi$-Selmer group is $Y_i$ since the boundary is corestriction of the point boundary on $B$, by halving and applying $\phi$. This holds also locally, using adjointness.

The $d_i+1$ independent corestricted point classes exhaust the dimension of $B(F)/2B(F)$, so $\psi B^+(F)=2B(F)$. It follows that $B^+(F)/\phi B(F)$ is $B^+(F)[\psi]/\phi(B(F)[2])=V_i^G$, since the binary torsion of $B(F)$ is diagonal. Subtracting these point dimensions from the two Selmer dimensions gives kernels of order $2^h$ on both Tate--Shafarevich groups. Their $2$-primary groups are finite, as one is finite and the other maps into it with finite kernel. Their orders are squares by the elliptic Cassels--Tate pairings, and differ by a factor at most two, hence agree. If $h=1$ the image of the first group has an element of order $2^{n-1}$ because its binary subgroup has order four and the kernel order two. Pairing with a partner of that order exhausts the other group. This proves the comparison.

Use $m$ of the translates with disjoint rational tail primes. At an A tail $K$ ramifies and $K^+$ is unramified. At a B tail the opposite holds. Thus every quadratic subfield of each $M$ ramifies at some tail where all other extensions are unramified. A nontrivial intersection with their compositum would be Galois with a nontrivial $2$-group as group, hence contain a quadratic field. This proves disjointness. The first step supplies infinitely many fields $F$.
\end{proof}

For an isogenous pair one can apply the construction to the first curve and any geometrically nonisogenous auxiliary curve, then transport the rank assertion by isogeny. For arbitrary original representatives the rank and finiteness of the $2$-primary groups are isogeny invariant. The explicit group formula concerns the representatives in Section~\ref{s:lifts}.

\section{Horizontal and finite boundaries}\label{s:cycles}

Let $X=E_1\times E_2$. Use rational coefficients. A principal chain is a sum of terms $(C,u,f)$ where $C$ is a smooth projective curve over $L$, $u=(u_1,u_2):C\to X$ and $f$ a nonzero rational function on each component. Write $\mC(X)$ for their space. Its horizontal boundary is the corresponding sum of $u_*\operatorname{div}(f)$ in the vector space $Z_0(X)_{\Q}$ of zero-cycles before rational equivalence. Let $e^{--}$ be the product of the two commuting projectors $(1-[-1]_{i,*})/2$ for negation in the two factors.

\subsection{The local spaces and averaging}

We use the finite invariants of \mycite{Section~3.2} place by place. Here are the conventions over $L$. Fix $v\mid p$, write $\operatorname{val}(p)=1$, and make the indicated local expressions first at a chosen geometric embedding. If both curves have potentially good reduction take
\[
 W_v=\Hom(\ov E_1,\ov E_2)_{\Q},\qquad
 Z_v=W_v^{G_{L_v}},
\]
with descent on the geometric good reductions. On a split regular semistable model retaining the maps set
\[
 i_v(C,u,f)=\sum_T\operatorname{val}_T(f)\,(\bar u_2)_*(\bar u_1)^* .
\]
Here $T$ runs over special components, the maps go through the Jacobian of the normalization, and the valuation divides the vertical order by the absolute ramification index. A constant map contributes zero. This is the odd--odd correspondence of the pushed-forward component.

If both curves are potentially multiplicative with identical splitting characters on $G_{L_v}$, choose orientations of the Tate circles and take $W_v=Z_v=\Q$. On the compact skeleton $\Gamma$ write $x_i$ for the two maps to the circles with their valuation lengths. Then
\[
 i_v(C,u,f)=\int_\Gamma\operatorname{val}(f)\,x_1'(s)x_2'(s)\,ds .
\]
In the remaining cases set $W_v=Z_v=0$. The model independence in the first case follows by common refinement, and in the second by subdivision and zero slopes on attached trees as in \mycite{Lemma~3.1}. Write $P_v$ for averaging onto $Z_v$. For a geometric term over a finite extension $H/L$ use
\begin{equation}\label{eq:avg}
 I_v=\sum_{w\mid v}\frac{[H_w:L_v]}{[H:L]}\,P_vi_{v,w}.
\end{equation}
Thus the average uses precisely the embeddings extending the specified embedding of $L$. Further field extension preserves it. For a term over $L$ sum over its geometric components. Normalized transfer of a geometric term to $L$ gives \eqref{eq:avg}. Only finitely many places contribute to any one chain, by spreading out, and $I_v e^{--}=I_v$.

Let $Z_v^{\rm gen}$ denote the invariants of the specialized geometric homomorphisms in the good case, and the entire matching circle line if the curves are geometrically isogenous. It is zero otherwise.

\begin{lemma}\label{lem:finite}
On each geometric component the projected total mass of the local measure belongs to $Z_v^{\rm gen}$. Constant functions on graphs with normalized transfer span $\bigoplus_v Z_v^{\rm gen}$. Allowing a horizontal boundary, $I$ spans $\bigoplus_v Z_v$.
\end{lemma}

\begin{proof}
The component sum for good models specializes a generic correspondence. For circles the zero mass assertion when there is no geometric isogeny is the local intersection identity of \mycite{Corollary~4.6}, applied over a common splitting field. For a graph of an isogeny the circle slope is constant and nonzero by composition with the dual. Choose a field defining each graph and one place over $v$. A generator of a principal positive power of that prime ideal gives a constant with no other finite valuations. Varying the graph and projecting spans the required generic directions.

We recall the isolation argument of \mycite{Lemma~3.4}, since here one must isolate $v$ even among the places of the same residue characteristic. In the good case use a sufficiently ample external product to cut a smooth generic curve with reduction containing a prescribed graph of a special isogeny. Take a nonzero section vanishing along the graph on the special product, lift by Serre vanishing and perturb to a smooth member by Bertini. Properness of a semistable model retaining the maps supplies a component dominating the graph. Its mass is a positive multiple of that graph's odd--odd class. For circles the split polygon construction in \mycite{Section~3.4} is over a finite extension of the local field. After subdivision use the chart $a=rz,\ s=zb,\ rzb=\pi$ above two nodes $ab=rs=\pi$. A transverse section at $r=b=0$ with $z$ a unit yields a segment on which the two coordinates have slopes of absolute value one. The generic linear systems in these constructions descend to $L$, since they are external products of origin bundles. The required local opens therefore contain curves over number fields. A smooth ample member is geometrically connected.

On a regular split model of the curve, any rational assignment of vertex values can be read as valuations of a function after a common scaling. Clear the denominators as a vertical divisor $D$. Subtract effective representatives of $D+nH$ and add representatives of $nH$ to obtain a principal divisor, with $H$ ample and $n$ sufficiently large. Choose the representatives avoiding nodes and containing no special component after residue extension. The valuations interpolate linearly on edges. Use one vertex of the prescribed mass, or an interior vertex after subdivision with both adjacent edges in the indicated interval. The resulting integral in the latter case is nonzero.

Take a number field of definition containing the necessary local data at one completion, by approximation and Krasner's lemma. Include in a finite list every completion over $v$ and all exceptions to smooth extension of the curve and maps. Approximate the function at the chosen completion and $1$ at all others on the list, using ratios of sections of the same sufficiently ample bundle. Valuations on the finitely many compact skeleta are unchanged under close approximation, since ratios of basis sections to a fixed nonzero section have no poles at nonclassical points there. Off the list the only mass is generic. Formula \eqref{eq:avg} gives a nonzero rational multiple of the chosen projected direction and only generic terms elsewhere. Subtract constant chains as above.
\end{proof}

\subsection{The symbol and its exceptional places}

Suppose the joint image of $e^{--}\partial$ and $I$ is proper. A nonzero rational linear functional annihilates it, giving
\begin{equation}\label{eq:functional}
 a(e^{--}\partial\xi)=\sum_v\lambda_v I_v(\xi).
\end{equation}
The family may have infinite support. Each $\lambda_v$ kills $Z_v^{\rm gen}$ by Lemma~\ref{lem:finite}. For geometric points define
\[
 b(P,Q)=a\big(e^{--}\operatorname{Av}_{L}[(P,Q)]\big),
\]
where $\operatorname{Av}_{L}$ is normalized transfer. This symbol is $G_L$-invariant. On a fixed axis translate, the divisor $[P+P']-[P]-[P']+[0]$ is principal and all its finite measurements vanish because the other map is constant. This proves additivity in each variable. Applying \eqref{eq:functional} to normalized transfers gives, for every geometric term,
\begin{equation}\label{eq:principal}
 \sum_x\ord_x(f)b(u_1(x),u_2(x))=\sum_v\lambda_v I_v(C,u,f).
\end{equation}
If $b=0$ then $a=0$ by the spanning property of point traces, and all $\lambda_v$ vanish by Lemma~\ref{lem:finite}. We shall obtain this contradiction when $E_1,E_2$ are nonisogenous over $L$.

The symbol pulls back under isogenies over $L$ with the same relation. In the good case precompose the functionals by pushforward of the special correspondence, and on circles by multiplication by the two slopes. These operations commute with averaging and preserve generic directions. Nonvanishing is preserved since the isogenies are geometrically surjective. We may therefore use the representatives of Section~\ref{s:lifts}.

\begin{lemma}\label{lem:movement}
Every symbol satisfying \eqref{eq:principal} with these vanishing conditions on $\lambda_v$ has the movement property of Section~\ref{s:move}.
\end{lemma}

\begin{proof}
Use the degree bound $c$. Outside a fixed finite set containing all bad places and small characteristics, every geometric isogeny between the reductions of degree $\le c^2$ lifts. In fact its kernel, of order prime to the characteristic, specializes from one of finitely many geometric subgroups. After taking the corresponding quotients, a nonzero difference of $j$-invariants stays nonzero away from finitely many places. Exclude also new equalities with $0,1728$ so all automorphisms lift. These exclusions can be made on $L$ by taking places below them.

On a special component let $u,v$ denote the elliptic maps of degrees $d_1,d_2\le c$ by additivity of total degree on specialization. If $\alpha=v_*u^*$ has degree $e>0$, the degree of $m\alpha u+nv$ is $m^2 e d_1+2mne+n^2d_2$, since the transpose is the dual isogeny. Nonnegativity gives $e\le d_1d_2$. Thus each component contributes a generic direction off the fixed set, independently of the function. At the remaining places a sufficiently small change of the defining section within its linear system has ratio of valuation zero on every testing skeleton after pullback. Indeed the ratio equals one plus a small linear combination of rational functions bounded there. Use all embeddings of the fields of definition over those places. Applying \eqref{eq:principal} component by component proves the assertion, as in \mycite{Lemma~8.3}.
\end{proof}

\subsection{The CM evaluation over an intermediate field}

We record the descent step carefully. We use the parametrization, reduction, Hilbert--Siegel and theta results of \mycite{Sections~29--31}, with a modification of the auxiliary places. No descent of the original elliptic curves to $\Q$ is required.

\begin{proposition}\label{prop:cm}
For the dihedral specialization in Section~\ref{s:twists}, suppose $b$ is $G_L$-invariant and satisfies \eqref{eq:principal}. Then $b(P_1,P_2)=0$ after undoing the two twists by the same square root.
\end{proposition}

\begin{proof}
The curves remain nonisogenous over $F$ by the retained image on geometric homomorphisms. They also remain nonisogenous over $J$. Otherwise the quadratic character of $J/F$ would occur in the geometric Hom space, by decomposing its $G_J$-invariants. That character is unramified at places of common good reduction by the action on prime-to-residue-characteristic Tate modules and trivial above the remaining finite places by the prescribed splitting. On the principal idèle $-1$ the finite factors are one and the real factors multiply to $(-1)^{[F:\Q]}=-1$. This contradicts reciprocity.

Let $\vartheta$ be a faithful character of $\Gal(M/J)$. The faithful complex plane of the dihedral group is induced both from the sign character of $s$ on $G_K$ and from either $\vartheta$ or $\vartheta^{-1}$ on $G_J$. Its multiplicity in $E_i(M)_{\C}$ is one by Frobenius reciprocity and Corollary~\ref{cor:twist}. The two rotation lines span its isotypic subspace, containing the untwisted point. Both rotation characters are trivial on base idèles, since transfer to the rotations multiplies a rotation by its inverse and squares a reflection.

We use the two arithmetic inputs \cite[Theorem~18.1]{Rec} and \cite[Corollary~1.3]{Orders}. The first applies over $F$ since the rational Tate modules are absolutely irreducible as in Section~\ref{s:lifts}. It gives parallel weight-two cuspidal representations $\Pi_i$ with trivial central character in unitary normalization, with all local factors and base change. The second gives order one for $L(A_i/K,z)$ at $1$ by rank one and the finiteness at two just proved. By the two inductions,
\[
 L(z-\tfrac12,\Pi_{i,J}\otimes\vartheta^{\pm1})=L(A_i/K,z).
\]
At finite places this is the induction identity on inertia invariants, with the return Frobenius on each orbit giving the factor upstairs. Thus the four central derivatives are nonzero. The local toric criterion selects the split quaternion algebra at all finite places, by sphericity or splitting of $J$, and the definite algebra at all real places. Since $[F:\Q]$ is odd and greater than one, switching a single real place gives the common compact Shimura curve tower for the algebra $B/F$ ramified at the other real places and nowhere finite. As in \mycite{Proposition~8.4}, use Jacquet--Langlands, the parametrization of \mycite{Proposition~29.1} and the Gross--Zagier formula \cite[Theorems~1.2 and 1.3, with erratum]{YZZ}. Nonzero local toric pairings can be chosen at the finitely many exceptional places and spherical vectors elsewhere. Each rotation line is therefore generated by a weighted sum of CM evaluations for $J$ on this tower. The parametrization result uses the elliptic curves over $F$, with endomorphism algebra $\Q$ and the indicated transfers.

\paragraph{Two auxiliary places.}
It remains to prove vanishing on individual pairs of these evaluations. Write $\pi_i$ for the finite parts on the adjoint tower. Choose two places $q_1,q_2$ of $F$ of different residue characteristics, split in $J$, of common good reduction, with different Frobenius traces on the two curves at each. These exist by Faltings over $J$ and Chebotarev over $F$. A trace difference on $G_J$ is visible in a finite torsion quotient. Exclude also all rational primes below bad places. Let $\mathcal T$ contain these two places and all places of $F$ over bad places of either curve over $L$. Call a CM point selected when its CM field splits throughout $\mathcal T$. In particular all points for $J$ are selected.

Fix a $G_F$-invariant rational divisor $D$ supported on selected points and trivial in the geometric rational Picard group at a neat level. Clear a multiple and take a defining function on each geometric component. Extend $b$ bilinearly to complex point spaces. We claim
\begin{equation}\label{eq:pic}
 \sum_x n_x b(u_1(x),u_2(x))=0,\qquad D=\sum_x n_x[x],
\end{equation}
for the parametrizations in $\pi_i$. At level $U$, the value of a parametrization $u$ at $x$ on a geometric component $C$ means $u([x]-K_C/(2g(C)-2))$. Here $K_C$ denotes the canonical class. The components have genus at least two and the normalized classes are compatible under étale level maps. First take actual maps over $F$ by clearing the denominators of these Abel maps and of the homomorphisms. Summing \eqref{eq:principal} over components and using one common field of definition gives \eqref{eq:avg} separately at each $v$ of $L$. At a chosen embedding inducing $w$ on $F$, the measure on a stable reduction graph has the atoms or edge densities of Section~\ref{s:cycles} composed with $\lambda_vP_v$. Its mass is zero by Lemma~\ref{lem:finite}. With the convention that the graph Laplacian sums outgoing derivatives, let $\Delta h$ equal this measure. Normalize by zero weighted sum of vertex values with weights $2g_a-2+\operatorname{valence}(a)$. The solution exists and is unique by the graph Laplacian on each connected component. Integration by parts gives the contribution $-h(D)$ after retracting points to the graph. These operations are bilinear in the two maps and hence extend to the parametrization spaces.

Choose $q$ among $q_1,q_2$ of residue characteristic different from that of $w$. This choice can be made separately in every summand of \eqref{eq:avg}. Vary only the two vectors at $q$. We recall why the proof of \mycite{Lemma~29.4} applies at this single embedding. The stable models and potentials pull back under these level changes by \mycite{Lemma~29.5}. Replace the level at $w$ by a maximal one, chosen so one map descends if at least one curve has good reduction there. The number of vertices mapping onto components at maximal level is bounded by the local level index times the number of geometric components there, uniformly in the shrinking level at $q$ by the component count in that lemma and the argument following it. At a contributing place with a good factor only these vertices can carry atoms. Otherwise $w\in\mathcal T$, and the selected points retract to these vertices by \mycite{Lemma~29.6}. Thus the restrictions of the potentials to selected points span spaces of uniformly bounded dimension, by linearity in the atoms in the first case and by the number of possible vertex values in the second.

Average on each selected $G_F$-orbit. Orbit averaging is compatible with projection between levels because pushforward preserves the uniform probability on a transitive finite set. The resulting equivariant map from $\pi_{1,q}\otimes\pi_{2,q}$ to functions on the inverse limit of selected orbits has finite-dimensional smooth image. Its open normal kernel contains $\mathrm{PSL}_2(F_q)$ by conjugating the two root groups. Each orbit stabilizer contains the local CM torus by reciprocity. Since this torus is split it surjects onto the determinant squareclasses, so the image is invariant under $\mathrm{PGL}_2(F_q)$. Distinct spherical eigenvalues rule out an invariant pairing. Hence every such orbit average is zero.

The coefficients of $D$ are constant on these $G_F$-orbits at every chosen embedding. Thus each term vanishes before taking the weighted sum over $L$-embeddings. This proves \eqref{eq:pic}. Using two places avoids imposing any vanishing condition at the other places over the same rational prime.

\paragraph{From Picard relations to pairs.}
We specify the remaining input from \mycite{Sections~30--31}. The symbol is $G_F$-invariant and the maps before extension of scalars are defined over $F$, so averaging any selected Picard relation gives \eqref{eq:pic} without changing its value. The extension of the functional to the Picard group with value zero on the normalized canonical class in \mycite{Lemma~31.1} uses only this relation and distinct spherical eigenvalues at one place, here $q_1$. The test functions in \mycite{Proposition~31.3} are supported on pairs with nonsingular split Gram matrix at every member of $\mathcal T$. This gives the required selected CM fields for each slice. The transformation argument of \mycite{Theorem~30.1} and the obstruction of \mycite{Lemma~31.4} allow any such finite split set. In the latter argument a global quaternion space differing at one real place must differ at a finite place. Outside $\mathcal T$ this is excluded by local theta occurrence. In $\mathcal T$ it is excluded by the split Gram matrix test, since the space there would be anisotropic. Thus every coefficient vanishes.

For a generator $y$ of $J/F$ in $B$, the pair $(y,1)$ has positive definite norm form split throughout $\mathcal T$. By the orbit calculation of \mycite{Lemma~31.2} a small test at this pair gives a positive multiple of the desired symbol with common orientation. The two orientations have equal values by conjugation, and the diagonal torus acts by the same reciprocity element on both evaluations. Independent right translations give all pairs, as in the conclusion of \mycite{Theorem~29.2}. This proves vanishing on the two isotypic planes and hence on the given points.
\end{proof}

\begin{theorem}\label{th:joint}
If $E_1,E_2$ are nonisogenous over $L$, the map
\[
 (e^{--}\partial,I):\mC(X)\longrightarrow
   e^{--}Z_0(X)_{\Q}\oplus\bigoplus_{v\ {\rm finite}} Z_v
\]
is surjective.
\end{theorem}

\begin{proof}
A nonzero annihilator gives a nonzero symbol as above. Pull back to the chosen representatives. Lemma~\ref{lem:movement} and Proposition~\ref{prop:setup} supply pencils with nonzero trace on every admissible cubic. Propositions~\ref{prop:base} and \ref{prop:criterion} supply one such cubic with the required ranks and splittings. All twelve points of its pullback form a single orbit over $k$, since the lower fiber is a field and the upper class ramifies on one sheet at a B tail. Proposition~\ref{prop:cm} kills one value and $G_L$-invariance kills all of them. This contradicts the prescribed trace.
\end{proof}

In particular one may prescribe zero horizontal boundary and obtain any finitely supported collection by a closed odd--odd chain by applying $e^{--}$ to the source. Conversely every odd--odd zero-cycle is a horizontal boundary with all finite coordinates zero. It is therefore rationally equivalent to zero.

\section{The Albanese kernel and changes of ground field}\label{s:chow}

For curves with origins write $\{P,Q\}=([P]-[0])\boxtimes([Q]-[0])$. Over the algebraic closure these symbols span the kernel of degree and addition by expanding a point on the product and using the group law on each axis. This is precisely the odd--odd part. Over any intermediate number field the rational Chow group identifies with the geometric invariants by finite definition of cycles and relations followed by normalized transfer. Isogenies on either axis induce isomorphisms on these kernels, since the composite with the dual multiplies the symbol by the degree. Consequently Theorem~\ref{th:joint} proves the asserted vanishing for nonisogenous pairs.

\subsection{The CM case}

\begin{proposition}\label{prop:square}
If $E/L$ has geometric complex multiplication, its square has zero rational Albanese kernel.
\end{proposition}

\begin{proof}
This case follows from the constructions of \mycite{Sections~32--37}. We explain why their ground field can be used here. Let $N$ be the imaginary quadratic endomorphism field. First replace the curve by an $L$-isogenous one with maximal order, dividing by the stable subgroup generated by $f\alpha E[f]$ for $\alpha\in\mathcal O_N$ and conductor $f$. On the lattice this replaces $\Lambda$ by $\mathcal O_N\Lambda$.

By the singular moduli theorem \cite{CM}, the degree of the resulting $j$ over $\Q$ is the class number of $N$, with conjugates indexed by ideal classes. Every conjugate is real because $L$ is totally real. Conjugation acts by inversion, so the class group has exponent dividing two. Its order also divides the odd degree $d$. Thus $j\in\Q$ and the class number is one.

On the geometric rational kernel $U_E$ of the square one has
\[
 \{P,Q\}=-\{Q,P\},\qquad \{\alpha P,Q\}=\{P,\alpha Q\}\quad(\alpha\in N).
\]
Indeed the odd--odd projection of the diagonal image of $[P]-[0]$ is zero by simultaneous negation. Apply an endomorphism on one axis and polarize, then clear denominators.

For $N=\Q(i),\Q(\sqrt{-3})$, respectively, take $m=4,3$. Twist the two factors oppositely by the cocycle from an $m$-th root of a rational prime unramified in $LN$. The character over $LN$ has order $m$ by the valuation, and a geometric isogeny would have to intertwine it with its inverse to descend to $L$. This is impossible since $N$ is commutative and the geometric endomorphisms are defined over $LN$. The twisted action on $U_E$ agrees with the original action by the displayed identities. Theorem~\ref{th:joint} applied to this nonisogenous pair proves the claim.

For all other $N$ the maximal-order curve is a quadratic twist of a model $E_*/\Q$. The common twist leaves $U_E$ unchanged as a Galois module. We use the following field choices in \cite{ATC}.
\begin{enumerate}
 \item In the cases $N=\Q(\sqrt{-2}),\Q(\sqrt{-7})$ include $L$ in the totally real field of descent in \mycite{Lemma~32.5} before choosing $v_*$ and $u$ in \mycite{Proposition~35.1}. The lattice data descend from the field of all totally real numbers, the real sign conditions persist since every real embedding extends, and one then chooses $v_*$ of norm $3\bmod4$ by Chebotarev over this enlarged field. The quartic character remains of full order at $v_*$ in the subsequent completely split extensions. The proof of that proposition gives the degree isomorphism on the Kummer surface over this field.
 \item Otherwise two is inert by the same lattice lemma. In \mycite{Proposition~36.1} include $L$ in the descent of the polarized surface and its two residual planes. The full residual image and the given endomorphism algebra already hold over the field of all totally real numbers. The fibration and the ordering cover in \mycite{Proposition~36.2} retain their geometric properties and real opens. Apply \mycite{Proposition~37.1} over this field. The movement lemma there, \mycite{Lemma~32.6}, allows every totally real ground field with these opens.
\end{enumerate}
In both cases \mycite{Lemma~32.4} now kills $U_{E_*}^{G_{k(i)}}$ for a totally real $k$ containing $L$. In that descent the matrix action on the symbols is by the determinant and multiplication on one axis by a trace-zero element of $N$ interchanges the two eigenspaces for $k(i)/k$. Taking the smaller space of $G_L$-invariants proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The axes and the origin split degree and addition. The kernel is zero by Theorem~\ref{th:joint} or, for an isogenous CM pair, by Proposition~\ref{prop:square} and isogeny invariance.
\end{proof}

\subsection{Elementary two-extensions and split Jacobians}

Denote the rational Albanese kernel on the product over $H$ by $U(H)$. The following descent describes the only possible new contribution in a multiquadratic extension.

\begin{corollary}\label{cor:multi}
Let $H/L$ be elementary abelian of exponent two. If the curves are geometrically nonisogenous or both have CM, then $U(H)=0$. For a non-CM square $U(H)=U(L)$ under restriction. More generally for a geometrically isogenous non-CM pair, $U(H)$ is concentrated in the character on the geometric Hom line if that character factors through $\Gal(H/L)$, and vanishes otherwise.
\end{corollary}

\begin{proof}
Each rational character $\chi$ of this group is quadratic or trivial. Its eigenspace identifies with the rational kernel over $L$ for $(E_1^\chi,E_2)$ by the effect of negation on a symbol. Apply Theorem~\ref{th:main}. In the non-CM case the only possible exception is the character making the new pair isogenous over $L$.
\end{proof}

For example, if $H/\Q$ is Galois with elementary abelian Sylow two-subgroup $P$ and $H^P$ totally real, the vanishing applies to geometrically nonisogenous pairs defined over $H^P$. This includes abelian fields of degree divisible by arbitrarily large powers of two whose Galois group has no element of order four, for pairs defined over the indicated odd part. Indeed every conjugation then lies in $P$.

\begin{corollary}\label{cor:curves}
Let $C_1,C_2$ be smooth projective geometrically connected curves over $L$. Suppose each Jacobian is $L$-isogenous to a product of elliptic curves and every pair across the two lists satisfies the hypotheses of Theorem~\ref{th:main}. Then degree and the two Jacobian coordinates, based at rational divisors of degree one with rational coefficients, induce an isomorphism on $\CH_0(C_1\times C_2)_{\Q}$. The analogous kernel on the Kummer resolution of $E_1\times E_2$ under the same hypotheses is zero, so degree alone is an isomorphism there.
\end{corollary}

\begin{proof}
Project away the two axes on zero-cycles using the chosen degree-one classes. Over the algebraic closure the remaining group is generated by products of degree-zero divisors. Homomorphisms of Jacobians up to isogeny act on such divisors by rational correspondences. One can choose pointed curves over a finite extension, pull the Poincaré bundle back by the Abel maps and the homomorphism, then average the correspondence to descend. Its action on degree-zero classes is the chosen homomorphism. The isogeny decompositions and their rational inverses give mutually inverse actions on the products, since this can be checked on the geometric generators. Taking invariants gives the sum of the elliptic kernels, all zero. For the Kummer assertion blowup preserves zero-cycles and the double quotient identifies rational classes with the invariants of simultaneous negation by transfer. Negation acts by $-1$ on each point group.
\end{proof}

\section{The part of the regulator supplied by the construction}\label{s:reg}

Suppose again that $E_1,E_2$ are nonisogenous over $L$. Put
\[
 V_\ell=H_1(E_{1,\ov L},\Q_\ell)\otimes H_1(E_{2,\ov L},\Q_\ell)
       \subset H^2(X_{\ov L},\Q_\ell)(2)
\]
using Poincaré duality. For a finite set $B$ of finite places write $H^1_{f,B}$ for the geometric classes finite in the sense of Bloch--Kato outside $B$. We use the system of realizations and the Galois comparison of \cite{Density,Mixed,ATC}. Define
\[
 W=\Hom_{\ov L}(E_1,E_2)_{\Q},\qquad
 t=\sum_{\sigma:L\hookrightarrow\R}\dim_{\Q} W^{c_\sigma},
\]
where $c_\sigma$ is conjugation at the embedding. Each summand is at most one since the endomorphism algebra over a real field is scalar.

\begin{theorem}\label{th:reg}
At every coefficient prime $\ell$, the cokernel of the projected regulator
\[
 \CH^2(X,1)_{\Q}\otimes_{\Q}\Q_\ell\longrightarrow H^1_g(L,V_\ell)
\]
has dimension at most $d-t$. More precisely, for every finite $B$ containing all places above $\ell$ there are $t+\sum_{v\in B}\dim Z_v$ independent classes of closed chains in $H^1_{f,B}(L,V_\ell)$. In particular the full regulator to $H^1_g(L,H^2(X_{\ov L},\Q_\ell)(2))$ is onto if the curves become isogenous over a totally real extension or if they are geometrically isogenous with CM.
\end{theorem}

\begin{proof}
We first detail the comparisons in use. A closed chain gives an extension in the rational category of simultaneous realizations over $L$, with coefficients in the tensor of the two first homologies. This is the construction of \mycite{Proposition~4.2}. Take the sum of the function classes in the relative motive for the finite set of boundary points, lift by closedness, and project by $e^{--}$. Uniqueness uses $\CH^0(D,1)_{\Q}=0$ for the finite reduced set $D$ of images. This construction and the comparison for algebraic pairs are over a number field. By \cite[Corollary~2.2]{Density} a rationally independent list of such extensions remains independent in Galois cohomology after extending scalars to $\Q_\ell$.

For $v\mid p$ and a coefficient prime $\lambda\ne p$, the local class modulo $H^1_f$ recovers $I_v$ and conversely on the span of these chains. Here is the local argument over $L_v$. The residue space after scalar extension identifies with the Weil--Deligne intertwiners between the two homologies by \mycite{Proposition~2.2}, stated over any number field. Its dimension is $\dim Z_v$. For potentially good reduction this is smooth proper specialization and Tate's theorem over the residue field after good reduction, followed by invariants for descent. For two Tate curves the maps on the two graded lines must commute with the nonzero monodromy, leaving one scalar exactly for matching characters. A good and a multiplicative factor have no common weight. The dimension holds also at $p$ as coefficient prime by the independence in \mycite{Corollary~2.3} and \cite[Section~14]{Density}.

At $\lambda\ne p$ apply the component test of \mycite{Lemma~4.4} over the strict henselization after a finite extension of $L_v$. It pairs the residue with a special divisor class by summing its component degrees times $\operatorname{val}_T(f)$. The tame character is that of $p$ and the normalization is $\operatorname{val}(p)=1$ even in a ramified extension. For good models this reads the intersection pairing with $I_v$, nondegenerate because the normalized graph of a nonzero homomorphism $a$ has square $-2\deg a$. For matching polygons the special class of \mycite{Lemma~4.5} reads $2I_v$. Both tests are local on the split models. In descending the good test, pair with an invariant class and sum the geometric components, which gives exactly \eqref{eq:avg} on normalized traces. Thus the test maps the residue to the measurement. By Theorem~\ref{th:joint} this map is onto and hence invertible by dimensions. This is the argument of \mycite{Proposition~4.7} with places of $L$ kept separate.

We now compute the dimension bound. The dual coefficient $V_\ell^{\vee}(1)$ is the Hom between the two rational Tate modules. It is semisimple of weight zero, with no global invariants by Faltings. Its geometric $H^1$ is zero by \cite[Proposition~2.1 and Theorem~13.1]{Mixed}. The original coefficient has no invariants by weight. The quotient of the de Rham realization by $\operatorname{Fil}^0$ has dimension three per embedding, and the dimension fixed by each real conjugation is two. The Euler formula and the vanishing of the dual obstruction \cite[Proposition~2.4]{Mixed} give
\begin{equation}\label{eq:dim}
 \dim H^1_{f,B}(L,V_\ell)=3d-2d+\sum_{v\in B}\dim Z_v .
\end{equation}

There are $t$ additional directions with all finite measurements zero. Choose a finite Galois splitting field $H/L$ for $W$ and put $\Delta=\Gal(H/L)$. Use the graph of each geometric homomorphism with a constant unit in $\mathcal O_H^\times$, project by $e^{--}$ and take normalized transfer. The resulting span contains the image of
\begin{equation}\label{eq:units}
 (W\otimes_{\Q}\mathcal O_H^\times{}_{\Q})^\Delta .
\end{equation}
Here the rational subscript on the unit group denotes tensoring with $\Q$. On restriction to $H$ its regulator is the divisor class tensored with the Kummer class of the unit, averaged over $\Delta$. This follows from the product formula for the cycle class, or by applying the constant function construction on the graph. The divisor classes embed as $W\otimes\Q_\ell(1)$ in $V_\ell$ with a Galois splitting, since the intersection form is nondegenerate on these graphs by the same self-intersection formula. Kummer theory embeds the units tensored with $\Q_\ell$ into $H^1(H,\Q_\ell(1))$. Consequently the indicated invariant space injects after scalar extension. Dirichlet's logarithmic unit theorem identifies the real unit module with the archimedean permutation representation minus one trivial copy. Frobenius reciprocity gives dimension $t-\dim W^\Delta=t$ in \eqref{eq:units}.

For each $v\in B$ take closed chains for a basis of $Z_v$ with all other measurements zero. Test a rational relation among these and the unit classes at one coefficient prime different from every residue characteristic in $B$. The local tests force all coefficients of the prescribed chains to vanish, and the unit calculation kills the remaining coefficients. By the injectivity after scalar extension the entire list is independent at $\ell$, including when $v\mid\ell$ occurs in the list. It lies in $H^1_{f,B}$ by the off-$\ell$ tests. This proves the bound by \eqref{eq:dim}, also after taking the union since every finite list of geometric classes lies in one such space.

If an isogeny exists over a totally real extension, each conjugation fixes a nonzero homomorphism. In the geometrically isogenous CM case the two-dimensional Hom space is a line over the CM field on which conjugation acts semilinearly. Its fixed space is one-dimensional over $\Q$ at every embedding. In both cases $t=d$. The remaining two axis summands of $H^2(2)$ are copies of $\Q_\ell(1)$ and their geometric classes are supplied by constants on the axes by Kummer theory, using the finite set of allowed valuations and then taking the union. This proves the assertion for the full product.
\end{proof}

\section{Exterior products over the algebraic numbers}\label{s:geometric}

We prove Theorem~\ref{th:exterior}. Passing to odd totally real fields in Theorem~\ref{th:main} allows us to apply it at a generating set of closed points. A second change of field, in the opposite direction by Weil restriction, then separates the conjugates of a symbol.

\subsection{Points of odd totally real degree}

\begin{lemma}\label{lem:totreal}
Let $X/L$ be smooth, projective and geometrically integral with an $L$-point $o$. Fix a finite extension $M/L$. Then $\CH_0(X)_{\Q}$ is generated by $[o]$ and classes of closed points with totally real residue field of odd degree over $L$ linearly disjoint from $M$.
\end{lemma}

\begin{proof}
For a closed point $x\ne o$ choose a smooth projective geometrically integral curve through $x,o$ by Bertini as in Section~\ref{s:move}, using $X$ itself in dimension one. On the curve take
\[
 D=2x+N o,\qquad m=\deg D,
\]
with $N$ large and odd. At each real place $D-mo$ belongs to the identity component of the real Jacobian. Indeed it is twice a real point of that Jacobian and the component group is killed by two. For the latter assertion lift a real point to the complex Lie algebra and add the lift to its conjugate.

As in Section~\ref{s:move}, sufficiently many points on the real component of $o$ realize every class in the identity component relative to the same number of copies of $o$. The sum map on a tuple has an open ball in its image by independence of evaluations of differentials. Adding enough copies covers the torus. Keeping spare submersive tuples allows avoidance of every diagonal. Thus $|D|$ has a nonempty real open of completely split reduced divisors at each real place. Use incidence with the curve extended by the normal closure of $M/L$. This incidence is integral by the projective bundle description, and finite étale over the open of reduced divisors. Hilbert irreducibility with these real opens gives a connected fiber. Hence a single closed point $z$ in $|D|$ has all the required properties. Push $2[x]=[z]-N[o]$ to $X$.
\end{proof}

For an abelian variety $A/L$ consider the summand
\[
 W(A)=e_1^-e_2^-e_A^-\CH_0(E_1\times E_2\times A)_{\Q},
 \qquad e_B^-=\tfrac12(1-[-1]_{B,*}).
\]
Here $e_i^-$ acts on $E_i$. On an elliptic curve it takes $[P]$ to $\delta(P)=[P]-[0]$.

\begin{proposition}\label{prop:odd3}
For every abelian variety $A/L$ and every pair $E_1,E_2/L$, including a repeated non-CM curve, $W(A)=0$.
\end{proposition}

\begin{proof}
First suppose the two curves are nonisogenous over $L$. Take $M$ to be a finite Galois extension over which all geometric homomorphisms between them are defined. For a point furnished by Lemma~\ref{lem:totreal} with residue field $K$, the action of $G_K$ on this Hom group has the same image as that of $G_L$. Thus the curves are still nonisogenous over $K$. The point is the pushforward of a $K$-rational tuple $(P,Q,a)$. Its projection is the pushforward of
\[
 \delta(P)\boxtimes\delta(Q)\boxtimes\tfrac12([a]-[-a]).
\]
The first two factors have zero product over $K$ by Theorem~\ref{th:main} applied with ground field $K$. The origin also projects to zero. This proves vanishing in the first case.

Now take a quadratic character $\chi$ nontrivial on $G_M$, for instance one ramified at a finite prime unramified in $M$. Twist $E_1$ and $A$ by $\chi$ using negation. A homomorphism from $E_1^\chi$ to $E_2$ over $L$ would give a vector of the geometric Hom lattice fixed by the twisted action of $G_M$. An element with sign $-1$ negates every vector, so this homomorphism is zero. On the geometric triply odd summand the two changes to the action cancel. Under the twist isomorphisms its Galois invariants are unchanged. Applying the first case to $(E_1^\chi,E_2,A^\chi)$ proves the proposition.
\end{proof}

\subsection{Separating the conjugates of a point}

\begin{proof}[Proof of Theorem~\ref{th:exterior}]
Write $\Omega=\ov{\Q}$. First let $C/\Omega$ be a smooth projective connected curve. Choose a finite extension $H/L$ over which $C$, two points $c,c_0$ of $C$ and $P,Q$ on the two elliptic curves are defined. Put
\[
 J=\operatorname{Jac}(C/H),\quad a=[c]-[c_0]\in J(H),
 \qquad A=\operatorname{Res}_{H/L}J.
\]
Over $\Omega$ the factors of $A$ are indexed by the $L$-embeddings $\tau$ of $H$ into $\Omega$. In the factor of our chosen inclusion $\iota$ place $a$, and in every other factor place zero. The resulting point $b$ is fixed by $G_H$. It is important to use this point with only one potentially nonzero coordinate.

Take the sum over $\sigma\in G_L/G_H$ of
\[
 \delta(\sigma P)\boxtimes\delta(\sigma Q)
 \boxtimes \tfrac12([\sigma b]-[-\sigma b]).
\]
This sum is invariant and triply odd, so it is zero by Proposition~\ref{prop:odd3} and rational descent. Push to the two elliptic factors and the $\iota$ factor of $A_\Omega$. For $\sigma\iota\ne\iota$ the last difference projects to $[0]-[0]$. Only the identity coset survives. The normalized Poincaré line bundle on $J_\Omega\times C$ acts by its first Chern class as a correspondence from points of $J$ to divisors of $C$. It takes $\tfrac12([a]-[-a])$ to $[c]-[c_0]$. This proves the required rational vanishing on curves.

Every degree-zero zero-cycle on $Y$ is a sum of differences of points. Cut a smooth connected curve through the two points of each difference and push the result forward. In dimension zero the claim is empty. Each integral product so obtained has degree zero and Albanese image zero, as seen on the separate factors. It is torsion by the rational vanishing. Roitman's theorem \cite[Theorem~4.1]{Bloch} gives integral vanishing. An isogeny onto either elliptic factor induces a surjection on geometric points and takes point differences to point differences, giving the isogeny variant.
\end{proof}

One must retain the conjugates until the last pushforward. For a Galois extension $H/L$ the restriction of the transfer of a symbol $u$ is $\sum_{\sigma\in\Gal(H/L)}\sigma u$. In particular the terms in this sum should keep their separate labels when one introduces a third point over $H$. Compare \cite[Corollary~3.3]{GL}, where all pairwise kernels over the base are assumed torsion. Here we use vanishing of a single pair over the fields in Lemma~\ref{lem:totreal}, after a twist if necessary. We need no conclusion on the kernel of a non-CM square and no pairwise hypothesis involving $Y$.

\subsection{Products of algebraically trivial cycles}

Keep the base $\Omega$. Call a curve \emph{split over $L$ up to geometric isogeny} here if its Jacobian over $\Omega$ is isogenous to a product of elliptic curves with models over the fixed $L$. No descent of the curve or the isogeny is required. For a smooth projective variety $X$ write $T(X)$ for its integral Albanese kernel. We always take varieties to be geometrically integral.

\begin{corollary}\label{cor:nil}
Let $z_1,z_2,z_3$ be algebraically trivial cycles of any codimensions on smooth projective varieties over $\Omega$. For $i=1,2$ suppose $z_i$ is a sum of images by integral correspondences of degree-zero divisors on curves split over $L$ up to geometric isogeny. Then
\[
                 z_1\boxtimes z_2\boxtimes z_3=0
\]
integrally. The three cycles may be distinct. The same conclusion holds for an intersection or a defined composition of such correspondences, in any order.
\end{corollary}

\begin{proof}
Over $\Omega$, a degree-zero divisor class on a curve of the indicated kind is the sum of images of elliptic point differences. Indeed a product isogeny onto the Jacobian is surjective on points, and the Poincaré line bundle gives each required integral correspondence. By the definition of algebraic equivalence, $z_3$ is a sum of images of point differences on arbitrary smooth connected curves. One can complete the parameter curves by taking closures of the families. Apply Theorem~\ref{th:exterior} and the external product of the three correspondences. Intersections use diagonal pullback and compositions also use proper pushforward.
\end{proof}

Voevodsky's nilpotence theorem \cite[Corollaries~3.2 and 3.3]{Voe} gives a vanishing power with rational coefficients for an algebraically trivial cycle. Here the exponent for the indicated sums is three, independent of the number of curves or the dimension, and the last cycle is unrestricted within algebraic equivalence to zero. In particular this applies to two divisors in $\operatorname{Pic}^0(X)$ if that abelian variety is isogenous over $\Omega$ to such a product. Use the Poincaré bundle on $\operatorname{Pic}^0(X)\times X$.

\begin{corollary}\label{cor:dom}
Suppose $X$ admits a dominant generically finite rational map from a product of curves split over $L$ up to geometric isogeny. Then for every smooth projective $Y/\Omega$,
\[
 T(X)\boxtimes\CH_0(Y)^0=0\qquad\text{in }\CH_0(X\times Y),
\]
where the superscript denotes the kernel of degree. In particular for a Kummer surface of an abelian surface isogenous to a product of two such elliptic curves, the exterior product of \emph{any} two degree-zero zero-cycles is zero. One may take the second cycle on an unrelated variety.
\end{corollary}

\begin{proof}
On the product of curves, expand points around fixed origins. The summands with no difference or one difference account exactly for degree and the Jacobian coordinates. Every remaining term has two differences on distinct factors. Apply Corollary~\ref{cor:nil} to them and the cycle on $Y$, and multiply by the unused factors.

For a rational map of degree $r$ write $\Gamma$ for its closed graph. On zero-cycles $\Gamma_*\,{}^t\Gamma_*=r$ by moving to the open of a finite étale map. Both correspondences preserve the Albanese kernels since their action on degree-zero classes induces a homomorphism of Albanese varieties. Thus the desired product is killed by $r$. It lies in the Albanese kernel of $X\times Y$ and hence vanishes by Roitman's theorem. For a Kummer surface compose the isogeny with the rational quotient map. The Albanese variety is zero since invariant one-forms under negation vanish.
\end{proof}

\begin{corollary}\label{cor:cube}
Let $A/\Omega$ be isogenous to a product of elliptic curves with models over $L$. The ideal $I$ of degree-zero classes in the integral Pontryagin ring $\CH_0(A)$ satisfies $I^{*3}=0$. In particular for all $x,y,z\in A(\Omega)$,
\[
 [x+y+z]+[x]+[y]+[z]=[x+y]+[x+z]+[y+z]+[0].
\]
In the notation of \cite{CNP}, every algebraic point belongs to $V_3$ after any embedding in $\C$.
\end{corollary}

\begin{proof}
The product $I*I$ lies in $T(A)$ by the four-term addition formula. Apply Corollary~\ref{cor:dom} with $Y=A$ and push by addition. Expand the product of the three point differences. Setting $x=y=z$ gives the last assertion.
\end{proof}

\begin{corollary}\label{cor:somekawa}
For any elliptic curves as in Theorem~\ref{th:exterior} and arbitrary abelian varieties $A_3,\ldots,A_r$ over $\Omega$, $r\ge3$, the integral Somekawa group
\[
 K(\Omega; E_1,E_2,A_3,\ldots,A_r)
\]
is zero. Over any number field of definition the corresponding group is torsion.
\end{corollary}

\begin{proof}
Over the algebraically closed field every generator is a symbol of points. Sending a point of the whole product to its symbol factors through $\CH_0$ by the curve relation \cite[Definition~2.9]{GL}, applied to the normalization of each curve with its projections. For the last $r-2$ entries take the difference of their tuple and the origin. Apply Theorem~\ref{th:exterior}. Every term with a zero coordinate has zero symbol, leaving exactly the chosen generator. The presentation by symbols and curve relations commutes with the union of finite fields of definition, since each relation uses finitely many data. A class over a number field is thus zero after finite extension. Transfer back kills it by the degree.
\end{proof}

\subsection{Incidence on Hilbert schemes of points}

For a smooth projective surface $S/\Omega$ write $S^{[n]}$ for its Hilbert scheme of length-$n$ subschemes. For an abelian surface $A$ put $K_{n-1}(A)$ equal to the fiber over zero of the summation map on $A^{[n]}$. We use smoothness and connectedness of the Hilbert scheme \cite[Theorem~2.4]{Fogarty} and the standard description of the generalized Kummer variety \cite[p.~1]{Fu}. For the decomposition of its zero-cycles in terms of the permutation action, see \cite{Lin}. Here the incidence map itself suffices over the algebraic numbers.

\begin{theorem}\label{th:incidence}
For each $n\ge2$ the correspondence sending a subscheme to its associated zero-cycle gives the following integral isomorphisms.
\begin{enumerate}
 \item If $S$ satisfies the hypothesis of Corollary~\ref{cor:dom} and has zero Albanese variety, then
 \[
  \CH_0(S^{[n]})^0\xrightarrow{\ \sim\ }\CH_0(S)^0 .
 \]
 \item For $A$ as in Corollary~\ref{cor:cube} of dimension two,
 \[
  \CH_0(K_{n-1}(A))^0\xrightarrow{\ \sim\ }T(A).
 \]
\end{enumerate}
\end{theorem}

\begin{proof}
In both cases let $\Gamma$ be the closed graph of the map from ordered distinct points to their union. Its source is $S^n$ in the first case and
\[
 B=\{(x_1,\ldots,x_n)\in A^n:\textstyle\sum x_i=0\}\simeq A^{n-1}
\]
in the second. Write $D$ for incidence, defined by the universal finite flat family. The homomorphism $\Gamma_*$ is symmetric in the factors and surjective on integral zero-cycles modulo rational equivalence by moving on the target to reduced subschemes and lifting points. It preserves degree. Moreover $D_*\Gamma_*=\sum_i(p_i)_*$ for the coordinate maps $p_i$, by moving on the source to the same open. This argument applies also when the formulas are subsequently evaluated on the diagonals.

In case \textup{(i)}, expand around one point of $S$. Terms with two differences vanish by Corollary~\ref{cor:dom}. The images of the single-difference axes under $\Gamma_*$ are identical by symmetry. On each such axis $D_*\Gamma_*$ is the identity on degree-zero classes. This proves the first isomorphism.

In case \textup{(ii)}, for $w\in B$ put $f(w)=\Gamma_*([w]-[0])$. The difference
\[
                 b(u,v)=f(u+v)-f(u)-f(v)
\]
is biadditive by Corollary~\ref{cor:cube} on $B$, since its additivity defect is the image of a triple Pontryagin product. For $i<n$ let $j_i(x)$ put $x$ in slot $i$ and $-x$ in slot $n$, and put $q(x)=f(j_i(x))$. By symmetry $q$ is independent of $i$ and even. If $i\ne j$, then $f(j_i(x)-j_j(x))=q(x)$, hence $b(j_i(x),j_j(x))=q(x)$. The mixed pairing is symmetric in $x,y$ by permuting $i,j$. Polarizing gives
\[
 2b(j_i(x),j_j(y))=q(x+y)-q(x)-q(y).
\]
For $n>2$ the right side is therefore biadditive. Expanding $w=\sum_{i<n}j_i(x_i)$ and using $x_n=-\sum_{i<n}x_i$ now gives
\[
                       2 f(w)=\sum_{i=1}^n q(x_i).
\]
For $n=2$ this equality follows from evenness alone.

The map $D_*$ has image in $T(A)$ on degree-zero classes by the sum condition. Write $Q_*=\Gamma_*(j_1)_*$. The last display gives $Q_*D_*=2$ there. In the opposite order $D_*Q_*=1+[-1]_*$ on degree-zero classes of $A$. On $T(A)$ this is doubling. Indeed $T(A)=I^{*2}$ integrally since $x\mapsto [x]-[0]$ modulo $I^{*2}$ is additive and inverse to addition there. Negation acts by $-1$ modulo $I^{*2}$ and the cube is zero. Moreover $T(A)$ is divisible by two since each product of two differences can be halved by halving one point, again using the zero cube. Thus $D_*$ is onto.

Finally the Albanese images of $f(w)$ are additive in $w$ by functoriality for correspondences. On each $j_i$ they are even and hence zero by divisibility of $A(\Omega)$. The classes $f(w)$ generate, so Roitman's theorem excludes torsion in the source of $D_*$. Its kernel, killed by two, is zero.
\end{proof}

For example, if $E/L$ is non-CM and $S$ is the Kummer surface of $E^2$, the degree-zero groups of $S^{[n]}$ and $K_{n-1}(E^2)$ over $\Omega$ are both identified with $T(E^2_\Omega)$ for every $n\ge2$. The vanishing of this last group remains open in our argument. When the geometric objects and incidence maps descend to a number field the isomorphisms hold there with rational coefficients, by Galois descent.

\subsection{The summands remaining over number fields}

\begin{corollary}\label{cor:structure}
Suppose $H/L$ is multiquadratic, possibly trivial, and $A/L$ is $L$-isogenous to a product of elliptic curves. Group the non-CM factors over $H$ by $H$-isogeny class, with representatives $B_j$ and multiplicities $m_j$. After making the isogeny choices one has
\[
 \CH_0(A_H)_{\Q}\simeq
 \Q\oplus A(H)_{\Q}\oplus
 \bigoplus_j T((B_j^2)_H)_{\Q}^{\,\oplus\binom{m_j}{2}} .
\]
Representatives may be chosen among the original factors, and for those the last terms are restrictions from $L$. For a product of curves with Jacobians split up to isogeny over $L$, use instead only pairs of elliptic factors coming from different curves. Replace $A(H)$ by the point group of the product of Jacobians.
\end{corollary}

\begin{proof}
First take a product of elliptic curves over $L$. The commuting projections to the origins and their complements give a direct sum indexed by subsets. On geometric classes each summand is spanned by products of point differences on precisely that subset, with origins elsewhere. Every summand with at least three indices vanishes by Theorem~\ref{th:exterior}. Pass to $G_H$-invariants and apply Corollary~\ref{cor:multi} to all pairs. Distinct $H$-isogeny classes give zero, and the same holds for CM pairs. The repeated non-CM classes give the displayed copies.

An isogeny from this product to $A$ is surjective on rational Chow groups by pullback and pushforward. It is also injective, since composing with an isogeny back gives multiplication by an integer $n>0$, acting by $n^s$ on a subset of size $s$. For curves use degree-one classes with rational coefficients and the Jacobian correspondences of Corollary~\ref{cor:curves} on every selected factor. This selects at most one elliptic factor per curve.
\end{proof}

\section*{Acknowledgment}
I proposed using the arithmetic tensor curve papers as a source of techniques, including their intermediate lemmas and corollaries, and asked for applications beyond the problems considered by the authors. This led to separating the prime prescription theorem in \cite{ATC} from the local choices made for the rational ground field.

Astra, an AI assistant from OpenAI, selected the change of ground field, developed the local and geometric arguments, checked the calculations and wrote the manuscript. The cited preprints are mathematical inputs. The checks accompanying this paper concern explicit formulas and finite calculations.

\end{document}